\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array}
\usepackage{enumitem,needspace}
\setlist{itemsep=3pt,topsep=5pt}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{25,61,99}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  pdftitle={Convergence Criteria for Measure-Valued Population Dynamics with Mutation and Horizontal Transfer},
  pdfsubject={Research manuscript: structural convergence, entropy, invasion, and condensation},
  pdfauthor={Zhenyu Sun}]{hyperref}
\providecommand{\doi}[1]{doi:\space\href{https://doi.org/#1}{\nolinkurl{#1}}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[2]

\title{\LARGE\bfseries Convergence Criteria for Measure-Valued\\
Population Dynamics with Mutation\\
and Horizontal Transfer}
\author{Zhenyu Sun}
\date{12 November 2026}

\begin{document}
\maketitle
\begin{abstract}
We study a measure-valued population equation on a compact trait space with positive baseline growth and competition, an additional mutation birth gain, and frequency-dependent horizontal transfer with an antisymmetric net kernel. We give sufficient conditions for convergence to a unique nonzero equilibrium. Separating total mass from trait frequencies yields positive mass bounds. Without mutation, maximal time-averaged fitness on the initial support tends to zero, and the endpoint measure in each joint subsequential limit is supported on the zero set of the limiting averaged fitness. Potential transfer and recipient-independent competition reduce the frequency dynamics to a normalized positive semigroup. For general transfer, a common-reference balance gives an entropy criterion allowing arbitrarily strong circulation. An adjoint-weighted entropy identity includes singular population components and the normalization correction in transfer. Mutation dissipates deviations in weighted composition, while a quadratic-form condition controls the remaining mass deviation; in finite dimensions, mutation can also compensate for negative directions of that form. A separate contraction criterion compares arbitrary trajectories using only coefficient bounds. Invariant resident laws yield invasion indices for recurrent environments. Examples exhibit bistability under complete reset mutation and periodic populations whose time averages are not equilibria. For rank-one mutation, we classify stationary frequencies, prove a critical lower bound ruling out exponential convergence from an initial point mass at a maximizer, and determine the condensate when the initial population assigns positive mass to the maximizing set.
\end{abstract}

\begingroup
\small
\tableofcontents
\endgroup
\newpage

\section{Introduction}
\label{intro:section}

\subsection{The population equation}

Let $\mathcal X$ be a nonempty compact metric space. In particular,
$\mathcal X$ may be a compact subset of $\mathbb R^d$.
Let $b,d:\mathcal X\to[0,\infty)$,
$C:\mathcal X^2\to(0,\infty)$, and
$\tau:\mathcal X^2\to[0,\infty)$ be continuous. Assume
\[
 r=b-d>0,\qquad 0\leq p\leq1,\qquad
 \alpha(x,y)=\tau(x,y)-\tau(y,x).
\]
Let $m(x,dy)$ be a Borel probability kernel. The measure $u_t$ records
population mass by trait, and $N_t=u_t(\mathcal X)$ is the total mass.
The coefficient $C(x,y)$ is the competitive effect of trait $y$ on trait
$x$, while $m(y,dx)$ gives the trait distribution of offspring produced
through the mutation term by a parent of trait $y$. For a nonzero finite
nonnegative initial measure $u_0$, consider
\begin{align}
 \frac{d}{dt}\int f(x)u_t(dx)
 ={}&
 \int f(x)\left[r(x)-\int C(x,y)u_t(dy)\right]u_t(dx)
 \nonumber\\
 &+p\int b(y)\left[\int f(x)m(y,dx)\right]u_t(dy)
 \nonumber\\
 &+\frac1{N_t}\iint f(x)\alpha(x,y)u_t(dx)u_t(dy),
 \qquad N_t=u_t(\mathcal X),
 \label{intro:eq-model}
\end{align}
for $f\in C(\mathcal X)$.
Here $b-d$ is the baseline net growth, and the mutation term is an
additional birth gain of rate $pb(y)$ per parent. Thus $p$ scales an
additional offspring channel; it does not replace a fraction of the
baseline births by mutant births. Integrating this gain gives the
effective growth $a=r+pb$ in the mass equation.

The transfer convention is that $\tau(x,y)$ describes conversion of a
trait-$y$ individual to trait $x$ through interaction with a trait-$x$
individual. Indeed, the last term of \eqref{intro:eq-model} equals
\begin{equation*}
 \frac1{N_t}\iint [f(x)-f(y)]\tau(x,y)u_t(dx)u_t(dy).
\end{equation*}
It vanishes for $f=1$. Its per-capita contribution depends on the trait
frequencies $u_t/N_t$, which explains the term frequency-dependent transfer.

We seek conditions ensuring a unique nonzero equilibrium that attracts
all nonzero initial populations, and limiting balance relations for
trajectories that need not converge. Conservation of mass under transfer
leaves the frequency dynamics free to circulate. Mutation can mix traits
while competition sustains multiple attracting equilibria. On a continuous
trait space, parent-independent mutation can also coexist with stationary measures having singular components. The convergence criteria below address these distinct
obstructions through normalized positive-semigroup representations, entropy
dissipation, or contraction of pairs of trajectories.

\subsection{Relation to existing work}

Measure-valued ecological and evolutionary equations with horizontal
transfer arise from individual-based population models; see
\citet{BilliardEtAl2018,ChampagnatMeleardTran2023}.
The latter survey states the weak population equation and finite-time
well-posedness in Proposition~3.1, and records the general long-time
problem with transfer as open in Section~3.1. Pure selection and competition have a more developed
asymptotic theory, including concentration and entropy methods under
additional assumptions on the interaction kernel
\cite{DesvillettesEtAl2008,JabinRaoul2011}.

For particular horizontal-transfer models, numerical and formal
Hamilton--Jacobi investigations reveal several evolutionary regimes
\cite{CalvezEtAl2020}. Stationary small-mutation analyses characterize
monomorphic and dimorphic states in a one-dimensional model
\cite{GarrizLeculierMirrahimi2024}. The constrained Hamilton--Jacobi theory
of \citet{GarrizMirrahimi2026} proves dynamic monomorphic regimes under
specific hypotheses, while identifying further questions for initial data
and parameters leading beyond those regimes. These diffusion and
small-mutation results address a different limiting problem from
\eqref{intro:eq-model} with a fixed, general mutation kernel.

Several established analytical methods underlie the results below.
The general relative entropy method uses direct and adjoint positive
eigenelements \cite{MichelMischlerPerthame2005}.
Positive non-conservative semigroups can be studied by conservative
transforms, generalized Doeblin conditions, and Harris-type theorems
\cite{BansayeCloezGabriel2020,BansayeEtAl2022}.
The role of boundary invariant laws in persistence is developed in
\citet{HofbauerSchreiber2010}. Continuous mutation--selection models also
exhibit concentration and changes in asymptotic profile
\cite{CalsinaEtAl2016}; spectral thresholds and convergence rates for the
house-of-cards model are studied in \citet{CloezGabriel2024}.
Coville and Girardin~\cite{CovilleGirardin2026} study existence, uniqueness,
and stability for structured population equations whose density-dependent
feedback is a fixed positive function times a scalar nonlocal functional.
In \eqref{intro:eq-model}, the competition kernel need not be separable,
and normalized transfer introduces a further nonlinear interaction.

We give direct proofs of the stated results for
\eqref{intro:eq-model}. The principal model-dependent calculations are
the joint averaged-environment conditions, the nonlinear remainder in
adjoint-weighted entropy, and the coupled contraction estimate for mass
and composition. The examples distinguish obstructions to uniqueness from
obstructions to convergence: nonlinear competition can produce bistability
even for two traits, while a spectral edge can prevent total variation
convergence in the continuum even when the stationary population is unique.

\subsection{Notation and convergence}

Write $\mathcal M(\mathcal X)$ for the finite signed Radon measures,
$\mathcal M_+(\mathcal X)$ for its positive cone, and
$\mathcal P(\mathcal X)$ for probability measures.
The total variation norm is
\[
 \|\mu\|_{\mathrm{TV}}=|\mu|(\mathcal X);
\]
two mutually singular probabilities have distance $2$.
Weak convergence means convergence against all functions in
$C(\mathcal X)$. A nonzero equilibrium is globally attracting in a stated
topology if every nonzero nonnegative initial measure converges to it in
that topology. This assertion concerns the full trajectory, without time
averaging. We use $\mu\sim\nu$ for mutual absolute continuity,
and $\mu\geq\nu$ for the order of measures.
For a real continuous function $f$ on a compact space, set
$f_-=\min f$, $f_+=\max f$, and
$\operatorname{osc}(f)=f_+-f_-$; $C_-$ and $C_+$ refer to extrema
on $\mathcal X^2$. In particular $b_-\geq r_->0$.

The operators and scalar competition average used below are
\begin{align*}
 B\mu(dx)&=\int b(y)m(y,dx)\mu(dy),&
 Q\mu&=B\mu-b\mu,& a&=r+pb,\\
 C\mu(x)&=\int C(x,y)\mu(dy),&
 A\mu(x)&=\int\alpha(x,y)\mu(dy),&
 \bar C(\nu)&=\int C\nu\,d\nu.
\end{align*}
The same symbol $M$ is used for the Markov kernel acting on functions
or measures:
$Mf(x)=\int f(y)m(x,dy)$ and
$(M\mu)(E)=\int m(x,E)\mu(dx)$.
When a scalar maximum is denoted by $M$ in the rank-one section,
its meaning is local to that section.

For probabilities $\pi,\nu$, the relative entropy is
\[
 \mathcal H(\pi\mid\nu)=
 \begin{cases}
 \displaystyle\int\log\frac{d\pi}{d\nu}\,d\pi,&\pi\ll\nu,\\
 +\infty,&\text{otherwise}.
 \end{cases}
\]
It is extended-valued when the displayed integral diverges.
The reference distribution is the first argument in the entropy estimates
below. Finiteness requires $\pi\ll\nu$; the evolving measure $\nu$
may still have a component singular with respect to $\pi$.

\subsection{Convergence mechanisms and their scope}

A common reset, or mutation minorization, means a bound
$m(x,E)\geq\eta q(E)$ for every trait $x$ and every Borel set $E$, with
one probability measure $q$ and one constant $\eta>0$. Complete reset
means $m(x,\cdot)=q$ independently of the parent trait. These conditions
provide quantitative mixing for the conservative generator $pQ$ when $p>0$;
the nonlinear population dynamics also depends on selection and competition.

Table~\ref{intro:table-mechanisms} summarizes the convergence criteria.
The hypotheses concern different features of the equation; the examples
show that one criterion may apply when another fails. Each row gives
the main conditions, with the complete assumptions in the cited result.

\begin{table}[!htbp]
\centering
\caption{Sufficient conditions for convergence. Except for the last row,
the conclusions hold for every nonzero nonnegative initial measure.}
\label{intro:table-mechanisms}
\vspace{4pt}
\normalsize
\renewcommand{\arraystretch}{1.12}
\setlength{\tabcolsep}{7pt}
\begin{tabularx}{\textwidth}{@{}>{\hsize=1.18\hsize\linewidth=\hsize\raggedright\arraybackslash}X >{\hsize=.82\hsize\linewidth=\hsize\raggedright\arraybackslash}X@{}}
\toprule
Criterion and main hypotheses & Conclusion and reference \\
\midrule
\textbf{Potential transfer.}
$C(x,y)=c(y)$ and $\alpha(x,y)=h(x)-h(y)$; $p>0$; a positive bounded
adjoint eigenfunction bounded away from zero and a common mutation reset,
or finitely many traits and irreducible mutation.
& Unique nonzero equilibrium; exponential convergence in total variation.
Theorem~\ref{sp:thm:doob-positive-eigenfunction} and
Corollary~\ref{sp:cor:finite-perron}. \\
\addlinespace[6pt]
\textbf{Common reference law.}
$Q\pi=0$, $C\pi$ and $a+A\pi$ constant; the competition form is
nonnegative on zero-mass measures; $p>0$ and $m\geq\eta\pi$.
& Unique nonzero equilibrium; exponential entropy decay and exponential
convergence in total variation. Theorem~\ref{ce:main}. \\
\addlinespace[6pt]
\textbf{Adjoint-weighted entropy.}
A stationary $u_*$, a positive bounded adjoint weight bounded away from
zero, and two positive semidefinite endpoint kernels;
$p>0$ and $m\geq\eta\nu_*$.
& Unique nonzero equilibrium; exponential convergence in total variation.
Theorem~\ref{we:thm-continuum}. \\
\addlinespace[6pt]
\textbf{Mutation-augmented entropy.}
Finitely many traits, a positive stationary state and adjoint weight;
$p>0$ and $m\geq\eta\nu_*$; both mutation-augmented endpoint matrices
are positive definite.
& Unique nonzero equilibrium; exponential convergence, allowing some negative
competition directions. Corollary~\ref{we:cor-augmented}. \\
\addlinespace[6pt]
\textbf{Mutation contraction.}
A common mutation reset satisfies the coupled inequalities
\eqref{ct:criterion}, which control selection, transfer, competition,
and the mass--frequency coupling.
& Unique nonzero equilibrium; exponential convergence in total variation,
without first solving the stationary equation. Theorem~\ref{ct:main}. \\
\addlinespace[6pt]
\textbf{Uniform trait dominance.}
$p=0$; a trait in the initial support has the fitness advantage
specified by \eqref{env:eq-dominance}.
& Weak concentration at that trait; total variation convergence of
frequencies exactly when it has initial atomic mass.
Theorem~\ref{env:thm-dominance}. \\
\bottomrule
\end{tabularx}
\end{table}

Several general statements precede these criteria.
The exact mass equation yields a positive absorbing interval
(Theorem~\ref{env:thm-wellposed}). A Feller mutation kernel gives a
weakly continuous semiflow, a compact attracting set, and existence of
a stationary measure (Theorem~\ref{env:thm-attractor}).
The merely measurable-kernel formulation still gives total variation
well-posedness, but may have no stationary measure at all
(Example~\ref{env:ex-nonfeller}).

Without mutation, the maximum of averaged fitness over the initial
support tends to zero along the full time axis. At a joint subsequential
limit, the limiting averaged fitness is nonpositive on that support, and
the endpoint population is supported on its zero set. This fitness depends
on two separate averages: the population measure and its normalized frequency
(Theorems~\ref{env:thm-uniformfitness}--\ref{env:thm-complementarity}).
Invariant occupation laws then describe stationary or recurrent resident
environments, and their invasion rates have an explicit two-average
formula (Proposition~\ref{env:prop-invasion}).
The rank-one mutation analysis gives exact spectral thresholds, a
family of condensed stationary states, and precise obstructions to
total variation or exponential convergence
(Section~\ref{sp:sec:rank-one-condensation}).

Mutation changes the averaged balance: the local growth coefficient excluding mutation influx can be strictly
negative at every resident trait because mutation continuously
supplies mass. Proposition~\ref{env:prop-mutation-average} gives the
general averaged inequality and the exact finite-dimensional logarithmic
balance, including this incoming mutation flux.


\section{Measure dynamics and mutation accessibility}
\label{env:sec-foundations}

Throughout this section, \(\mathcal X\) is a compact metric space. All measures
are finite Radon measures. We use the full total variation norm, so that
\(\|\mu-\nu\|_{\mathrm{TV}}\leq 2\) for probability measures. The mutation
kernel is initially assumed only to be a Borel probability kernel.
Set
\[
 (B\mu)(E)=\int_{\mathcal X}b(y)m(y,E)\,\mu(dy),\qquad
 Q\mu=B\mu-b\mu,\qquad a=r+pb,
\]
and write
\[
 (C\mu)(x)=\int_{\mathcal X}C(x,y)\,\mu(dy),\qquad
 (A\mu)(x)=\int_{\mathcal X}\alpha(x,y)\,\mu(dy).
\]
For \(u\geq0\) with \(N=u(\mathcal X)>0\), define
\[
 \nu=\frac{u}{N},\qquad
 h_u=r-Cu+A\nu,\qquad
 \mathcal F(u)=h_u u+pBu .
\]
The equation under consideration is \(\dot u=\mathcal F(u)\).
We call \(h_u\) the local ecological growth coefficient. It is the
multiplication coefficient before adding mutation influx, so for \(p>0\)
it need not equal the total per-capita growth of a resident trait.
The quantity \(a=r+pb\) includes the additional mutation birth gain.
The mass equation bounds population size independently of its composition;
the frequency equation retains the interactions that determine which
traits persist.

\begin{theorem}[Total variation well-posedness and mass regulation]
\label{env:thm-wellposed}
Let \(r,b,C,\alpha\) satisfy the standing assumptions, with
\(r_->0\), \(C_->0\), and \(\alpha(x,y)=-\alpha(y,x)\).
For every nonzero \(u_0\geq0\), the equation has a unique global solution
\[
 u\in C^1([0,\infty);\mathcal M(\mathcal X))
\]
in total variation. It is nonnegative and has positive total mass.
Every weak solution tested against \(C(\mathcal X)\) agrees with this
solution. Its mass and frequency satisfy
\begin{align}
 N'&=N\{\langle a,\nu\rangle-N\langle C\nu,\nu\rangle\},
 \label{env:eq-mass}\\
 \nu'&=pQ\nu+
 \{a-\langle a,\nu\rangle
 -N(C\nu-\langle C\nu,\nu\rangle)+A\nu\}\nu .
 \label{env:eq-frequency}
\end{align}
In particular,
\begin{equation}
 a_-N-C_+N^2\leq N'\leq a_+N-C_-N^2 .
 \label{env:eq-logistic}
\end{equation}
Consequently,
\begin{equation}
 \min\{N_0,a_-/C_+\}\leq N_t
 \leq\max\{N_0,a_+/C_-\}\qquad(t\geq0)
 \label{env:eq-orbitmass}
\end{equation}
and
\begin{equation}
 \liminf_{t\to\infty}N_t\geq a_-/C_+,\qquad
 \limsup_{t\to\infty}N_t\leq a_+/C_- .
 \label{env:eq-asympmass}
\end{equation}
\end{theorem}

\begin{proof}
The operator \(B\) is positive and bounded on total variation, with norm
at most \(b_+\). Multiplication by a bounded function is also bounded.
On every set where the total variation norms are bounded and the signed
mass is bounded away from zero, the map
\[
 u\longmapsto (r-Cu)u+\frac{(Au)u}{u(\mathcal X)}+pBu
\]
is locally Lipschitz in total variation. Banach-space ordinary
differential equation theory therefore gives local existence and
uniqueness. Positivity follows from the variation-of-constants formula:
the local multiplication term has a bounded negative part on bounded
positive sets, and the gain \(pBu\) is nonnegative.

Integrating the equation eliminates the transfer term because
\(\iint\alpha(x,y)u(dx)u(dy)=0\). The mutation gain has mass
\(p\langle b,u\rangle\), which yields \eqref{env:eq-mass}.
Differentiating \(u/N\) gives \eqref{env:eq-frequency}.
Comparison with scalar logistic equations proves
\eqref{env:eq-logistic}--\eqref{env:eq-asympmass}. These estimates prevent
both finite-time blow-up and approach to the zero-mass singularity.
The solution therefore extends globally.

For completeness, suppose a weak solution is given in the formulation
using continuous test functions. Its mass satisfies the same comparison
bounds. On a bounded time interval, the weak equation gives
\[
 \left|\frac{d}{dt}\langle f,u_t\rangle\right|
 \leq K\|f\|_\infty
 \qquad(f\in C(\mathcal X))
\]
with \(K\) independent of \(f\). The dual characterization of total
variation for Radon measures implies
\(\|u_t-u_s\|_{\mathrm{TV}}\leq K|t-s|\).
Thus the path is total variation continuous. Since \(\mathcal F\) is
locally Lipschitz, \(\mathcal F(u_t)\) is total variation continuous.
The integrated weak equation is consequently the corresponding
Banach-space integral equation. Uniqueness identifies the two solutions.
\end{proof}

\begin{remark}
The decomposition \(pBu=pQu+pb\,u\) separates conservative redistribution
from the additional growth \(pb\). The original gain \(pBu\) has total
mass \(p\langle b,u\rangle\).
Equation \eqref{env:eq-asympmass} excludes extinction of the entire
population under the standing positive-growth assumptions. It gives no
positive lower bound for the mass of each trait. In finite dimensions,
coordinate persistence follows under the mutation hypotheses of
Proposition~\ref{env:prop-mutation-lower} or the mutation-free boundary-law
condition of Theorem~\ref{env:thm-persistence}.
\end{remark}

Set
\begin{equation}
 \ell=\frac{a_-}{2C_+},\qquad U=\frac{2a_+}{C_-},\qquad
 \mathcal K=\{u\geq0:\ell\leq u(\mathcal X)\leq U\}.
 \label{env:eq-slab}
\end{equation}
The mutation kernel is called Feller if
\[
 Mf(x):=\int_{\mathcal X}f(y)m(x,dy)\in C(\mathcal X)
 \quad\text{for every }f\in C(\mathcal X).
\]

\begin{theorem}[Weak compactness, attraction, and stationary states]
\label{env:thm-attractor}
Assume \(p=0\), or assume that \(m\) is Feller.
The solution maps \(S_tu_0=u_t\) form a weakly continuous semiflow on
the nonzero positive measures. The slab \(\mathcal K\) is weakly compact,
convex, and positively invariant. It absorbs every nonzero orbit, and
the absorption time is uniform when the initial masses lie in a fixed
compact subinterval of \((0,\infty)\).

The set
\begin{equation}
 \mathfrak A=\bigcap_{t\geq0}S_t\mathcal K
 \label{env:eq-attractor}
\end{equation}
is nonempty, weakly compact, and fully invariant:
\(S_t\mathfrak A=\mathfrak A\) for \(t\geq0\).
It attracts \(\mathcal K\) uniformly in any metric inducing the weak
topology, and attracts every nonzero orbit. Every omega-limit set is
nonempty, weakly compact, connected, and fully invariant.
There is at least one nonzero equilibrium in \(\mathcal K\).
\end{theorem}

\begin{proof}
Compactness of \(\mathcal X\) makes every positive bounded-mass set
weakly relatively compact; weak mass continuity makes \(\mathcal K\)
compact. Its convexity is immediate. Logistic comparison proves
positive invariance and the stated absorption properties.

To prove weak continuity, consider \(u_{0,n}\rightharpoonup u_0\ne0\).
On each bounded time interval, their solutions lie in a common mass
annulus and have uniformly bounded total variation speeds. The
Arzela--Ascoli argument in the metrizable weak topology produces
subsequential convergence of paths, uniformly on compact time
intervals. For a continuous kernel, weak convergence of bounded
measures implies uniform convergence of its potentials. Moreover,
\(B^*f=bMf\) is continuous under the Feller assumption.
These properties allow passage to the limit in the integrated weak
equation. Uniqueness from Theorem~\ref{env:thm-wellposed} identifies the
limit and proves convergence of the entire sequence.

The sets \(S_t\mathcal K\) are nonempty compact sets decreasing with
\(t\). Their intersection is therefore nonempty and compact.
For the reverse inclusion in full invariance, take \(v\in\mathfrak A\)
and, for integers \(n\), choose \(z_n\in\mathcal K\) with
\(S_{n+t}z_n=v\). A convergent subsequence of \(S_nz_n\) has limit in
\(\mathfrak A\), and continuity gives a preimage of \(v\) under \(S_t\).
Uniform attraction follows by contradiction: any sequence
\(S_{t_n}z_n\), \(t_n\to\infty\), \(z_n\in\mathcal K\), has limit points
in every \(S_T\mathcal K\), hence in \(\mathfrak A\).
The omega-limit assertions follow from the same compactness argument;
connectedness follows by intersecting the nested closures of the
continuous orbit tails.

For existence of an equilibrium, choose \(h>0\) so small that
\[
 h(C_+U+\|\alpha\|_\infty)\leq1,\qquad
 2hC_+U\leq1.
\]
Then \(T_hu=u+h\mathcal F(u)\) is nonnegative for \(u\in\mathcal K\).
Its mass is bounded below and above, respectively, by
\[
 f_-(N)=N+h(a_-N-C_+N^2),\qquad
 f_+(N)=N+h(a_+N-C_-N^2).
\]
Both comparison functions are increasing on \([\ell,U]\), and
\(f_-(\ell)\geq\ell\), \(f_+(U)\leq U\).
Thus \(T_h\mathcal K\subseteq\mathcal K\).
The map \(T_h\) is weakly continuous. The Schauder--Tychonoff fixed
point theorem yields \(u_*=T_hu_*\), hence \(\mathcal F(u_*)=0\).
\end{proof}

\begin{remark}
The attraction in Theorem~\ref{env:thm-attractor} is weak attraction.
No total variation compactness is asserted. Uniform absorption over
all nonzero initial measures with arbitrarily small masses is also
excluded: even a scalar logistic equation requires arbitrarily long
times to leave a neighbourhood of zero.
\end{remark}

\begin{proposition}[Mutation accessibility]
\label{env:prop-accessibility}
Suppose \(p>0\), let \(\nu_0=u_0/N_0\), and define
\begin{equation}
 \Lambda=\sum_{k=0}^{\infty}2^{-k-1}M^k\nu_0,\qquad
 S=\operatorname{supp}\Lambda.
 \label{env:eq-accessible}
\end{equation}
For every \(t>0\), \(u_t\) and \(\Lambda\) are mutually absolutely
continuous. In particular, \(\operatorname{supp}u_t=S\).
If \(m\) is Feller, then \(m(x,S)=1\) for every \(x\in S\), and \(S\)
is the smallest closed mutation-invariant set containing
\(\operatorname{supp}u_0\). When \(p=0\), one instead has \(u_t\sim u_0\).
\end{proposition}

\begin{proof}
The standing assumptions imply \(b_-\geq r_->0\).
Along a fixed orbit, \(h_{u_t}\) is uniformly bounded by some \(H\).
Positive semigroup comparison gives
\[
 e^{-Ht}e^{ptB}u_0\leq u_t\leq e^{Ht}e^{ptB}u_0.
\]
For every \(k\geq0\),
\[
 b_-^kM^ku_0\leq B^ku_0\leq b_+^kM^ku_0.
\]
All coefficients of \(e^{ptB}\) are positive when \(t,p>0\), so this
series and \(\Lambda\) have exactly the same null sets.
For \(p=0\), the usual multiplicative solution formula gives
\(u_t\sim u_0\).

Since \(M\Lambda=2\Lambda-\nu_0\leq2\Lambda\), we have
\[
 \int m(x,\mathcal X\setminus S)\,\Lambda(dx)=0.
\]
For a Feller kernel the integrand is lower semicontinuous, because
\(\mathcal X\setminus S\) is open. Positivity at any point of \(S\)
would therefore imply positivity on a set of positive \(\Lambda\)
mass, a contradiction. This proves mutation invariance of \(S\).
If another closed mutation-invariant set contains
\(\operatorname{supp}u_0\), every \(M^k\nu_0\) is supported on that set,
which proves minimality.
\end{proof}

\begin{proposition}[Eventual lower bounds supplied by mutation]
\label{env:prop-mutation-lower}
If \(p>0\) and \(m(x,\cdot)\geq\eta\pi_0(\cdot)\) for some probability
measure \(\pi_0\) and \(\eta>0\), then there is \(\delta>0\), depending
only on the coefficients and the absorbing slab, such that every
nonzero orbit eventually satisfies \(u_t\geq\delta\pi_0\).
For a finite trait space, irreducibility of \(B\) is enough to obtain
an eventual positive lower bound for every coordinate.
\end{proposition}

\begin{proof}
On \(\mathcal K\), let \(h_u\geq-H\), with \(H>0\). Then
\[
 \dot u\geq-Hu+p\eta b_-\ell\,\pi_0.
\]
Integration on each unit interval after entry into \(\mathcal K\)
gives
\[
 u_{t+1}\geq p\eta b_-\ell\frac{1-e^{-H}}{H}\,\pi_0.
\]
In the finite irreducible case, the comparison
\[
 u_{t+1}\geq e^{-H}e^{pB}u_t
\]
and strict positivity of every entry of \(e^{pB}\), together with
\(N_t\geq\ell\), give the coordinate bounds.
\end{proof}

\begin{example}[A weak limit that is not stationary]
\label{env:ex-nonfeller}
The Feller assumption cannot be omitted from the weak dynamical
conclusions. Let
\[
 \mathcal X=\{0\}\cup\{1/n:n\geq1\},\qquad
 T(1/n)=1/(n+1),\qquad T(0)=1,
\]
and put \(m(x,\cdot)=\delta_{T(x)}\).
Take \(b=r=C=p=1\) and \(d=\tau=0\).
All coefficient assumptions hold, but \(m\) is not Feller.
For \(u_0=2\delta_1\), the solution is
\[
 u_t=2e^{-t}\sum_{k=0}^{\infty}\frac{t^k}{k!}\delta_{1/(k+1)}.
\]
It has constant mass \(2\) and converges weakly to \(2\delta_0\).
The vector field at that limit equals
\[
 \mathcal F(2\delta_0)=2(\delta_1-\delta_0)\ne0.
\]
In fact, this example has no nonzero equilibrium. An equilibrium
would have mass \(2\) and its normalized measure would satisfy
\(M\nu=\nu\). Since \(T\) has no preimage of \(0\), invariance forces
\(\nu(\{0\})=0\); then \(\nu(\{1\})=0\), and recursively every point
has zero mass. This is impossible for a probability measure on the
countable space \(\mathcal X\).
\end{example}

\subsection{Averaged balance in the presence of mutation}

The coefficient \(h_u=r-Cu+A(u/N)\) omits the nonnegative mutation
influx. At a positive finite-dimensional equilibrium, a negative value
of \(h_u(i)\) can be balanced by incoming offspring. The next result
separates this local coefficient from total logarithmic growth and shows
which averaged inequality survives for a general mutation kernel.

\begin{proposition}[Averaged mutation-input balance]
\label{env:prop-mutation-average}
Assume \(p>0\), let \(S=\operatorname{supp}\Lambda\) be the reachable
support in Proposition~\ref{env:prop-accessibility}, and define
\[
 \overline u_T=\frac1T\int_0^T u_t\,dt,\qquad
 \overline\nu_T=\frac1T\int_0^T\nu_t\,dt,\qquad
 F_T=r-C\overline u_T+A\overline\nu_T.
\]
Then, without any Feller assumption,
\begin{equation}
 \limsup_{T\to\infty}\max_{x\in S}F_T(x)\leq0.
 \label{env:eq-mutation-average-upper}
\end{equation}
In particular, every weak cluster pair
\((\overline u,\overline\nu)\) satisfies
\[
 r-C\overline u+A\overline\nu\leq0\quad\hbox{on }S.
\]
Equality of the maximum to zero and concentration on the zero set
are not asserted.

If the trait space is finite and \(B\) is irreducible, then for
every \(s>0\) and every coordinate \(i\),
\begin{equation}
 \frac1T\int_s^T
 \left[h_{u_t}(i)+p\frac{(Bu_t)_i}{u_i(t)}\right]dt
 =\frac{\log u_i(T)-\log u_i(s)}{T}
 =O(T^{-1}).
 \label{env:eq-mutation-logbalance}
\end{equation}
There are coefficient-dependent constants \(\kappa_i>0\) such that
\begin{equation}
 \limsup_{T\to\infty}F_T(i)\leq-\kappa_i<0 .
 \label{env:eq-mutation-strict}
\end{equation}
\end{proposition}

\begin{proof}
Fix \(s>0\). Proposition~\ref{env:prop-accessibility} gives
\(\operatorname{supp}u_s=S\). Along the orbit, let
\[
 R_+=\max\{N_0,a_+/C_-\},\qquad
 H=\sup_{t\geq0,x\in\mathcal X}|h_{u_t}(x)|<\infty.
\]
The nonnegative mutation gain and variation of constants imply the
measure inequality
\[
 u_T(dx)\geq
 \exp\left(\int_s^T h_{u_t}(x)\,dt\right)u_s(dx),
 \qquad T\geq s.
\]
The functions \(F_T\) have a common modulus of continuity
\[
 \omega(\delta)=\omega_r(\delta)
 +R_+\omega_C(\delta)+\omega_\alpha(\delta).
\]
For fixed \(\delta>0\), compactness of the support gives
\[
 q_s(\delta)=\inf_{x\in S}u_s(B(x,\delta))>0
\]
by a finite-cover argument. At a maximizer of \(F_T|_S\), the
preceding measure inequality therefore yields
\[
 R_+\geq N_T\geq
 q_s(\delta)\exp\{T(\max_SF_T-\omega(\delta))-Hs\}.
\]
Consequently
\[
 \max_SF_T\leq
 \omega(\delta)+
 \frac{Hs+\log(R_+/q_s(\delta))}{T}.
\]
First let \(T\to\infty\), and then let \(\delta\downarrow0\).
Weak convergence of the environmental averages gives uniform
convergence of their continuous-kernel potentials, which proves
the cluster-pair assertion.

For finite irreducible mutation, all coordinates are positive for
every positive time. Proposition~\ref{env:prop-mutation-lower}
gives an eventual common lower bound \(u_i(t)\geq\delta_*>0\),
while eventually \(N_t\leq U\). The component equation can thus
be divided by \(u_i(t)\) and integrated from any \(s>0\).
The logarithms in \eqref{env:eq-mutation-logbalance} are uniformly
bounded for \(T\geq s\), proving the \(O(T^{-1})\) estimate.
Finally,
\[
 p\frac{(Bu_t)_i}{u_i(t)}
 \geq\frac{p\delta_*}{U}(B\mathbf1)_i=:\kappa_i>0
\]
for all sufficiently large \(t\).
Every row of an irreducible mutation matrix is nonzero.
The bounded contribution of the initial interval does not affect
the time average, so \eqref{env:eq-mutation-strict} follows.
\end{proof}

\begin{example}[Negative local growth balanced by mutation]
\label{env:ex-mutation-local-fitness}
On a one-point trait space, take \(b>0\), \(0<r\leq b\),
\(C=c>0\), \(p>0\), and the unique probability mutation kernel.
The positive equilibrium has mass \(N_*=(r+pb)/c\), and its local
coefficient is
\[
 h_*=r-cN_*=-pb<0.
\]
The mutation gain exactly compensates this loss. Thus, with
mutation present, even a stationary population may have a
strictly negative maximal local averaged fitness and an empty
zero-fitness set.
\end{example}

\section{Accumulated fitness and averaged environments}
\label{env:sec-averages}

Assume \(p=0\) throughout this section, and let
\(S=\operatorname{supp}u_0\). Set
\[
 \overline u_T=\frac1T\int_0^T u_s\,ds,\qquad
 \overline\nu_T=\frac1T\int_0^T\nu_s\,ds,\qquad
 F_T=r-C\overline u_T+A\overline\nu_T.
\]
These integrals may be taken in total variation; equivalently they
are characterized by integration against continuous test functions.
These two averages enter separately because competition acts through
\(u_t=N_t\nu_t\), whereas transfer acts through \(\nu_t\).
Their limits need not describe a stationary population.
The mutation-free equation is multiplicative at each trait and gives
\begin{equation}
 u_T(dx)=e^{TF_T(x)}u_0(dx).
 \label{env:eq-exponential}
\end{equation}
Put
\[
 R_-=\min\{N_0,r_-/C_+\},\qquad
 R_+=\max\{N_0,r_+/C_-\}.
\]
Then \(R_-\leq N_t\leq R_+\).

\begin{theorem}[Uniform maximal averaged fitness]
\label{env:thm-uniformfitness}
Let \(M_T=\max_SF_T\). Then
\[
 \lim_{T\to\infty}M_T=0.
\]
More precisely, define
\[
 q(\delta)=\inf_{x\in S}u_0(B(x,\delta)).
\]
For every \(\delta>0\), \(q(\delta)>0\).
If \(\omega\) is any common modulus of continuity of the functions
\(F_T|_S\), then
\begin{equation}
 \frac{\log(R_-/N_0)}{T}
 \leq M_T
 \leq \omega(\delta)+\frac1T\log\frac{R_+}{q(\delta)}.
 \label{env:eq-laplace}
\end{equation}
One such modulus is
\[
 \omega(\delta)=\omega_r(\delta)
 +R_+\omega_C(\delta)+\omega_\alpha(\delta),
\]
where the kernel moduli refer to their first variable, uniformly in
the second variable.

If, for \(0<\delta\leq\delta_0\),
\[
 \omega(\delta)\leq L\delta^\beta,\qquad
 q(\delta)\geq c\delta^\kappa
\]
with \(L,c>0\), \(\beta>0\), and \(\kappa\geq0\), then, whenever
\(T^{-1/\beta}\leq\delta_0\),
\begin{equation}
 M_T\leq
 \frac{(\kappa/\beta)\log T+L+\log(R_+/c)}{T}.
 \label{env:eq-lograte}
\end{equation}
For every \(\varepsilon>0\) and every \(T\) with
\(T^{-1/\beta}\leq\delta_0\), the moving fitness-deficit set satisfies
\begin{equation}
 \nu_T\{F_T\leq M_T-\varepsilon\}
 \leq \frac{N_0}{c}e^L T^{\kappa/\beta}e^{-\varepsilon T}.
 \label{env:eq-deficit}
\end{equation}
\end{theorem}

\begin{proof}
Compactness of \(S\) and the definition of support imply \(q(\delta)>0\):
choose a finite cover of \(S\) by balls of radius \(\delta/2\), each
centred in \(S\). If \(x\in B(x_j,\delta/2)\), then
\(B(x_j,\delta/2)\subset B(x,\delta)\). The minimum of the
positive masses of these finitely many balls is a lower bound.

The upper estimate \(N_T\leq N_0e^{TM_T}\) proves the lower bound in
\eqref{env:eq-laplace}. Let \(x_T\in S\) maximize \(F_T\).
On \(B(x_T,\delta)\cap S\), one has
\(F_T\geq M_T-\omega(\delta)\), and hence
\[
 N_T\geq q(\delta)e^{T(M_T-\omega(\delta))}.
\]
This proves the upper bound. First let \(T\to\infty\), then
\(\delta\downarrow0\), to obtain \(M_T\to0\).
Taking \(\delta=T^{-1/\beta}\) gives \eqref{env:eq-lograte}.
Finally,
\[
 u_T\{F_T\leq M_T-\varepsilon\}
 \leq N_0e^{T(M_T-\varepsilon)}.
\]
Dividing by the preceding lower bound for \(N_T\), with the same
choice of \(\delta\), proves \eqref{env:eq-deficit}.
\end{proof}

\begin{remark}
For a finite support with positive atomic weights,
\(q(\delta)\) is bounded below uniformly as \(\delta\downarrow0\).
The maximal averaged fitness is then \(O(T^{-1})\).
The logarithmic factor in \eqref{env:eq-lograte} records the cost of
finding initial mass in a shrinking neighbourhood of a maximizing
trait.
\end{remark}

\begin{theorem}[Joint-limit complementarity]
\label{env:thm-complementarity}
Suppose \(T_j\to\infty\) and
\[
 u_{T_j}\rightharpoonup v,\qquad
 \overline u_{T_j}\rightharpoonup\overline u,\qquad
 \overline\nu_{T_j}\rightharpoonup\overline\nu.
\]
Set \(F=r-C\overline u+A\overline\nu\). Then
\begin{equation}
 F\leq0\ \hbox{on }S,\qquad
 \max_SF=0,\qquad
 \operatorname{supp}v\subseteq S\cap\{F=0\}.
 \label{env:eq-complementarity}
\end{equation}
Moreover,
\begin{equation}
 \frac{r_-}{C_+}\overline\nu
 \leq\overline u
 \leq\frac{r_+}{C_-}\overline\nu
 \label{env:eq-averageorder}
\end{equation}
in the order of measures.
\end{theorem}

\begin{proof}
Continuous kernels map weakly convergent bounded measures to
uniformly convergent potentials, so \(F_{T_j}\to F\) uniformly.
Theorem~\ref{env:thm-uniformfitness} gives \(\max_SF=0\), which also
implies \(F\leq0\).
Every point where \(F<0\) has a neighbourhood \(O\) and an
\(\varepsilon>0\) such that \(F_{T_j}\leq-\varepsilon\) on \(O\)
for all sufficiently large \(j\). Formula \eqref{env:eq-exponential}
gives \(u_{T_j}(O)\leq N_0e^{-\varepsilon T_j}\).
The Portmanteau theorem yields \(v(O)=0\).
Finally, \eqref{env:eq-asympmass} and \(u_t=N_t\nu_t\), integrated
against a nonnegative continuous function and averaged in time,
give \eqref{env:eq-averageorder}.
\end{proof}

\begin{corollary}[A convergent averaged environment]
\label{env:cor-fullaverage}
If \(F_T\to F\) uniformly as \(T\to\infty\), every weak limit of
\(u_T\), \(\nu_T\), \(\overline u_T\), or \(\overline\nu_T\) is
supported on \(S\cap\{F=0\}\).
In particular, if this zero set is the singleton \(\{x_*\}\), then
\[
 \nu_t\rightharpoonup\delta_{x_*},\qquad
 N_t\longrightarrow\frac{r(x_*)}{C(x_*,x_*)},\qquad
 u_t\rightharpoonup\frac{r(x_*)}{C(x_*,x_*)}\delta_{x_*}.
\]
\end{corollary}

\begin{proof}
On each compact subset of \(\{F<0\}\), formula
\eqref{env:eq-exponential} now gives exponential decay for every
sufficiently large time. This decay also forces vanishing of all
time-averaged masses there; the positive lower bound on \(N_t\)
gives the same conclusion for frequencies.
If the zero set is a singleton, compactness yields convergence of
the entire frequency trajectory. Then
\(\langle r,\nu_t\rangle\to r(x_*)\) and
\(\langle C\nu_t,\nu_t\rangle\to C(x_*,x_*)\).
The variable \(z_t=1/N_t\) satisfies
\[
 z_t'=\langle C\nu_t,\nu_t\rangle-\langle r,\nu_t\rangle z_t.
\]
Comparison with asymptotically constant linear equations proves
the claimed mass limit.
\end{proof}

\begin{corollary}[An equilibrium obtained from convergent averages]
\label{env:cor-meanstationary}
Assume \(p=0\), \(N_t\to N_*>0\), and
\(\overline\nu_T\rightharpoonup\nu_*\).
Then \(N_*\nu_*\) is an equilibrium, and
\[
 r-N_*C\nu_*+A\nu_*\leq0\quad\hbox{on }S,\qquad
 r-N_*C\nu_*+A\nu_*=0\quad\hbox{on }\operatorname{supp}\nu_*.
\]
The frequency trajectory itself need not converge.
\end{corollary}

\begin{proof}
Boundedness and convergence of \(N_t\) imply
\(\overline u_T\rightharpoonup N_*\nu_*\).
Thus \(F_T\) converges uniformly to the displayed fitness.
Corollary~\ref{env:cor-fullaverage} puts \(\nu_*\) on its zero
set, and Theorem~\ref{env:thm-complementarity} makes it
nonpositive on \(S\). Multiplication by \(N_*\nu_*\) yields
the stationary equation.
\end{proof}

\begin{remark}
The endpoint limit \(v\) in
Theorem~\ref{env:thm-complementarity} generally differs from both
time averages. One cannot replace \(\overline u\) by \(v\), or
\(\overline\nu\) by \(v/v(\mathcal X)\), without an additional
convergence argument. If the two time averages converge along the
entire time axis, Corollary~\ref{env:cor-fullaverage} also gives
\(\operatorname{supp}\overline u
=\operatorname{supp}\overline\nu\subseteq\{F=0\}\).
\end{remark}

\subsection{A coefficient criterion for selection of one trait}

The preceding estimates also yield a convergence criterion involving
only coefficient inequalities and the initial support.

\begin{theorem}[Uniform trait dominance]
\label{env:thm-dominance}
Assume \(p=0\), let \(S=\operatorname{supp}u_0\), and let
\(\ell=r_-/(2C_+)\), \(U=2r_+/C_-\).
Suppose \(x_*\in S\) and a continuous function \(\Delta:S\to[0,\infty)\)
satisfy \(\Delta^{-1}(0)=\{x_*\}\) and
\begin{equation}
 \begin{split}
 r(x)-r(x_*)&-N\{C(x,y)-C(x_*,y)\}\\
 &+\alpha(x,y)-\alpha(x_*,y)\leq-\Delta(x)
 \end{split}
 \qquad
 \begin{matrix}
 x,y\in S,\\ N\in[\ell,U].
 \end{matrix}
 \label{env:eq-dominance}
\end{equation}
Then
\[
 \nu_t\rightharpoonup\delta_{x_*},\qquad
 u_t\rightharpoonup\frac{r(x_*)}{C(x_*,x_*)}\delta_{x_*}.
\]
For each subset \(E\) closed in \(S\) with \(x_*\notin E\), the frequency
\(\nu_t(E)\) tends to zero exponentially.
If \(u_0(\{x_*\})>0\), the frequency convergence holds in total
variation. If \(u_0(\{x_*\})=0\), then
\(\|\nu_t-\delta_{x_*}\|_{\mathrm{TV}}=2\) for every finite \(t\).
The coefficient condition need only be checked at \(N=\ell\) and
\(N=U\).
\end{theorem}

\begin{proof}
After a finite time \(t_0\), the mass belongs to \([\ell,U]\).
Integrating \eqref{env:eq-dominance} against \(\nu_t(dy)\) yields
\[
 h_{u_t}(x)-h_{u_t}(x_*)\leq-\Delta(x),\qquad t\geq t_0.
\]
The bounded contribution of the initial interval gives a constant
\(K_0\) such that
\begin{equation}
 T\{F_T(x)-F_T(x_*)\}\leq K_0-T\Delta(x),
 \qquad T\geq t_0,\ x\in S.
 \label{env:eq-dominance-gap}
\end{equation}
Let \(E\) be closed and avoid \(x_*\), and put
\(\Delta_E=\min_E\Delta>0\).
Choose a ball about \(x_*\) whose radius is small enough that the
common modulus of continuity of \(F_T\) is at most \(\Delta_E/2\).
The initial measure of this ball is positive. Comparing its
contribution to \eqref{env:eq-exponential} with the contribution
of \(E\), using \eqref{env:eq-dominance-gap}, proves
\(\nu_T(E)\leq K_Ee^{-\Delta_ET/2}\).
This proves weak concentration; the mass limit follows as in
Corollary~\ref{env:cor-fullaverage}.

If \(a_0=u_0(\{x_*\})>0\), the exact atomic mass is
\(u_T(\{x_*\})=a_0e^{TF_T(x_*)}\). Thus
\[
 \frac{u_T(S\setminus\{x_*\})}{u_T(\{x_*\})}
 \leq \frac{e^{K_0}}{a_0}
 \int_{S\setminus\{x_*\}}e^{-T\Delta(x)}u_0(dx)\longrightarrow0
\]
by dominated convergence. This gives total variation convergence.
When \(a_0=0\), absolute continuity with respect to \(u_0\)
preserves zero mass at \(x_*\), so the total variation distance
between the two probabilities is exactly \(2\).
The final assertion follows from the affine dependence on \(N\).
\end{proof}

\begin{remark}[The role of the initial support]
\label{env:rem-manyequilibria}
For \(p=0\), every \(x\in\mathcal X\) yields an equilibrium
\[
 u^x=\frac{r(x)}{C(x,x)}\delta_x .
\]
Therefore, on a trait space containing more than one point,
uniqueness and global attraction over all nonzero initial measures
are impossible in the mutation-free model.
Theorem~\ref{env:thm-dominance} specifies its basin through the
presence of \(x_*\) in the initial support. This qualification is
essential even when the coefficient inequalities are strict.
\end{remark}

\section{Invariant resident laws and invasion}
\label{env:sec-invasion}

Assume the weak semiflow hypotheses of
Theorem~\ref{env:thm-attractor}. Invariant resident laws below are
probability measures on the absorbing compact set \(\mathcal K\).
An occupation law records how time is distributed over population states,
rather than over traits. It retains the joint variation of total mass and
composition that the two environmental averages alone do not determine.
For a fixed orbit, define its occupation law
\[
 \Pi_T=\frac1T\int_0^T\delta_{u_t}\,dt .
\]
The barycentres of probability laws on bounded-mass sets are
understood weakly, by duality with \(C(\mathcal X)\).

\begin{proposition}[Invariant occupation laws]
\label{env:prop-occupation}
Every sequence \(T_j\to\infty\) has a subsequence along which
\(\Pi_{T_j}\) converges weakly to an invariant probability law
\(\Pi\), supported on \(\omega(u_0)\).
For every \(f\in C(\mathcal X)\),
\begin{equation}
 \int\left[\langle f h_u,u\rangle+p\langle f,Bu\rangle\right]
 \Pi(du)=0,
 \label{env:eq-statistical}
\end{equation}
and
\begin{equation}
 \int\left[\langle a,\nu\rangle
 -N\langle C\nu,\nu\rangle\right]\Pi(du)=0 .
 \label{env:eq-logbalance}
\end{equation}
The barycentres
\[
 \overline u_\Pi=\int u\,\Pi(du),\qquad
 \overline\nu_\Pi=\int \frac{u}{u(\mathcal X)}\,\Pi(du)
\]
are the corresponding limits of the two environmental averages.
If \(p=0\) and \(S=\operatorname{supp}u_0\), then
\begin{equation}
 r-C\overline u_\Pi+A\overline\nu_\Pi\leq0
 \quad\hbox{on }S,\qquad
 \max_S(r-C\overline u_\Pi+A\overline\nu_\Pi)=0 .
 \label{env:eq-occupationfitness}
\end{equation}
\end{proposition}

\begin{proof}
The orbit lies in a weak compact mass annulus. Occupation laws
are therefore relatively compact. For a bounded continuous
function \(\Phi\) on that annulus and \(s>0\),
\[
 \left|\int(\Phi\circ S_s-\Phi)\,d\Pi_T\right|
 \leq\frac{2s\|\Phi\|_\infty}{T}.
\]
Weak continuity of \(S_s\) gives invariance in the limit.
Orbit tails approach the omega-limit set, which proves the
support assertion.
Integrating the derivatives of \(\langle f,u_t\rangle\) and
\(\log N_t\), dividing by \(T\), and using their boundedness
proves \eqref{env:eq-statistical} and
\eqref{env:eq-logbalance}. The integrands are weakly continuous.
The maps \(u\mapsto u\) and \(u\mapsto u/u(\mathcal X)\), tested
against a continuous function, are also weakly continuous on
the mass annulus, which identifies the barycentres.
Equation \eqref{env:eq-occupationfitness} follows from
Theorem~\ref{env:thm-uniformfitness}.
\end{proof}

\begin{remark}
The law \(\Pi=\delta_{u_*}\) represents a stationary resident.
The time distribution on a periodic orbit represents a periodic
resident. More general invariant laws describe recurrent
environments without assuming a single limiting state.
The barycentre \(\overline u_\Pi\) need not be an equilibrium:
the stationary moment identity contains
\(\mathbb E_\Pi[u\otimes u]\) and
\(\mathbb E_\Pi[u\otimes u/N]\).
In particular,
\(\overline u_\Pi=\overline N_\Pi\,\overline\nu_\Pi\)
need not hold.
\end{remark}

\begin{proposition}[Scalar invasion in an ergodic resident environment]
\label{env:prop-invasion}
Assume \(p=0\) and let \(\Pi\) be an ergodic invariant resident law.
A rare trait \(x\), absent from the resident, has linearized equation
\[
 w'=h_{u_t}(x)w.
\]
For \(\Pi\)-almost every resident initial state,
\begin{equation}
 \lim_{t\to\infty}\frac1t\log\frac{w_t}{w_0}
 =\Lambda(x,\Pi)
 :=r(x)-(C\overline u_\Pi)(x)+(A\overline\nu_\Pi)(x).
 \label{env:eq-invasionindex}
\end{equation}
For a finite trait space, each resident coordinate is either
zero \(\Pi\)-almost everywhere or positive \(\Pi\)-almost everywhere.
In the latter case its invasion index equals zero.
\end{proposition}

\begin{proof}
The first statement follows from the exact logarithmic growth
formula and the ergodic theorem, since \(h_u(x)\) is bounded and
continuous on the resident mass annulus.
In finite dimensions, the events \(\{u_i=0\}\) and \(\{u_i>0\}\)
are invariant for the mutation-free flow, so ergodicity gives
the dichotomy. In the positive case choose \(\delta>0\) with
\(\Pi\{u_i\geq\delta\}>0\). There are resident trajectories
that are typical for the ergodic theorem and return to this
set at arbitrarily large times. Along the return times,
\[
 \frac{\log u_i(t)-\log u_i(0)}{t}\longrightarrow0,
\]
because \(\delta\leq u_i(t)\leq U\). Its full-time limit is the
ergodic mean \(\Lambda_i(\Pi)\), so that mean is zero.
\end{proof}

For a nonergodic invariant law, the integral on the right-hand
side of \eqref{env:eq-invasionindex} still defines
\(\Lambda(x,\Pi)\). It is the average of the growth indices of
the ergodic components, rather than a constant growth rate
along almost every individual resident trajectory.

\subsection{A finite-dimensional persistence theorem}

A positive scalar invasion index describes growth in the linearized
rare-trait equation. Uniform persistence of all traits requires control
of the boundary environments that an interior trajectory can approach.
The next theorem obtains this control from a single positive weighted
sum of invasion indices over every boundary invariant law. Its proof
uses an average Lyapunov function; the broader structured-population
theory is developed in \cite{HofbauerSchreiber2010}.

\begin{theorem}[Persistence from boundary invariant laws]
\label{env:thm-persistence}
Let \(\mathcal X=\{1,\ldots,n\}\), \(p=0\), and let
\[
 \mathcal K_\partial
 =\{u\in\mathcal K:\text{some }u_i=0\}.
 \]
Suppose there are \(c_i>0\) such that
\begin{equation}
 \sum_{i=1}^n c_i\Lambda_i(\Pi)>0
 \label{env:eq-persistencecriterion}
\end{equation}
for every invariant probability law supported on
\(\mathcal K_\partial\).
Then there is \(\delta>0\), depending only on the coefficients
and \(c_i\), such that every solution with \(u_i(0)>0\) for all
\(i\) satisfies
\[
 \liminf_{t\to\infty}u_i(t)\geq\delta
 \qquad(i=1,\ldots,n).
\]
\end{theorem}

\begin{proof}
If the boundary is empty, compactness of \(\mathcal K\) already
gives the conclusion. Otherwise, write
\(g(u)=\sum_i c_i h_u(i)\). The set of invariant
probability laws on the compact boundary is compact. Hence
\eqref{env:eq-persistencecriterion} has a uniform positive
lower bound, say \(\rho>0\).
There is \(T>0\) such that
\[
 \frac1T\int_0^Tg(S_su)\,ds\geq\rho/2
 \qquad(u\in\mathcal K_\partial).
\]
Otherwise, boundary occupation laws along time intervals
whose lengths tend to infinity would have an invariant limit
with integral at most \(\rho/2\). Continuity extends this
inequality, with \(\rho/4\), to a neighbourhood of the boundary.

Let \(P(u)=\prod_i u_i^{c_i}\). It vanishes precisely on the
boundary. Choose \(\varepsilon>0\) so that
\(\{P\leq\varepsilon\}\cap\mathcal K\) lies in that
neighbourhood. For an interior point in this set,
\[
 P(S_Tu)\geq e^{\rho T/4}P(u).
\]
Let \(G=\sup_{\mathcal K}|g|\). For points with
\(P(u)>\varepsilon\), one always has
\[
 P(S_Tu)\geq e^{-GT}\varepsilon.
\]
Consequently the discrete sequence \(P(S_{kT}u)\), once the
orbit enters \(\mathcal K\), eventually stays above
\(\varepsilon e^{-GT}\). Between sampling times it stays
above \(\varepsilon e^{-2GT}\).
Since every coordinate is at most \(U\), this lower bound
for the product gives a positive lower bound for every
coordinate, uniformly over positive initial states.
\end{proof}

\begin{example}[Invadable boundary equilibria without persistence]
\label{env:ex-mayleonard}
Consider the mutation-free, transfer-free three-trait system
with \(r_i=1\) and
\[
 C=\begin{pmatrix}
 1&a&b\\ b&1&a\\ a&b&1
 \end{pmatrix},
 \qquad a>1>b>0,\qquad s:=a+b-2>0 .
\]
This is the classical cyclic competition family studied in
\cite{MayLeonard1975}. The only positive-mass boundary
equilibria are the three unit vectors. Each can be invaded
by one missing trait, whose growth rate is \(1-b>0\).
Nevertheless the invariant law
\[
 \Pi_\partial=\tfrac13(\delta_{e_1}+\delta_{e_2}+\delta_{e_3})
\]
has
\[
 \Lambda_i(\Pi_\partial)=\frac{2-a-b}{3}<0
 \qquad(i=1,2,3).
\]
Thus \eqref{env:eq-persistencecriterion} fails for every
choice of positive weights.

The failure of persistence can also be seen directly. Write
\(u=Nq\), \(\sum_iq_i=1\), and \(H=q_1q_2q_3\).
For positive solutions,
\[
 \frac{d}{dt}\log H
 =-sN\left(1-3\sum_{i<j}q_iq_j\right)
 =-\frac{sN}{2}\sum_{i<j}(q_i-q_j)^2\leq0.
\]
If \(q(0)\ne(1/3,1/3,1/3)\), the limit of \(H\) must be
zero. Indeed, a positive limit would keep the trajectory
away from the boundary. Compactness and invariance would
then force its omega-limit set into the equality set
\(q_1=q_2=q_3\), where \(H=1/27>H(0)\), contradicting
monotonicity. Hence such solutions approach the extinction
boundary in frequency despite invadability of every
boundary equilibrium.
\end{example}

\subsection{Mutation classes and positive linear growth}

For a finite trait space, write \(B_{ij}=b_jm(j,\{i\})\), so columns
index parent traits and rows index offspring traits. With mutation,
a resident face is invariant only when no mutation flows from that face
to its complement. Let \(R\) denote the resident trait set and let
\(J\) be its complement, so that \(B_{JR}=0\).
Linearization in the rare traits then gives
\begin{equation}
 w'=\left[\operatorname{diag}\bigl(h_{u_t}|_J\bigr)
          +pB_{JJ}\right]w.
 \label{env:eq-rarecocycle}
\end{equation}
The dependence of the resident environment on \(w\) contributes
only to higher-order terms in this transverse equation.
For a stationary resident the relevant rate is the spectral
bound of the constant Metzler matrix. For a periodic resident
it is the logarithm of the spectral radius of the period
map, divided by the period. For an ergodic resident law,
subadditivity gives the top matrix Lyapunov exponent.
If \(p>0\) and \(B_{JJ}\) is irreducible, bounded coefficients and positivity
of its exponential identify a common principal growth rate
for nonzero positive rare populations.
The same discussion applies to an autonomous block of the
missing-trait system; couplings from other missing blocks
must be retained when they are present.

In an infinite-dimensional trait class, one can similarly
define the positive evolution family and an operator-norm
growth rate. A principal positive direction and identification
of that rate with growth from arbitrary positive initial
measures require additional positivity or compactness.
Feller continuity alone does not provide those conclusions.
Moreover, if mutation directly supplies a missing class,
its dynamics are inhomogeneous; an invasion equation of the
homogeneous form \eqref{env:eq-rarecocycle} is then inappropriate.

\section{Potential differences and circulation}
\label{tg:section}

Only the net transfer kernel $\alpha=\tau-\tau^{\mathsf T}$ enters the
deterministic equation. Conversely, every continuous antisymmetric kernel is
realized by the nonnegative continuous rate $\tau(x,y)=\max\{\alpha(x,y),0\}$.

\begin{proposition}[Potential differences and triangular circulation]
\label{tg:potential}
For a continuous antisymmetric kernel $\alpha$, the following are equivalent:
\begin{enumerate}
\item there is $h\in C(\mathcal X)$ such that
      $\alpha(x,y)=h(x)-h(y)$;
\item $\alpha(x,y)+\alpha(y,z)+\alpha(z,x)=0$ for all $x,y,z\in\mathcal X$.
\end{enumerate}
The potential $h$ is unique up to an additive constant.
\end{proposition}
\begin{proof}
A potential difference has zero sum around a triangle. Conversely, fix
$x_0\in\mathcal X$ and put $h(x)=\alpha(x,x_0)$. The triangle with vertices
$x,y,x_0$ gives the representation. Subtracting two representations shows
that their potentials differ by a constant.
\end{proof}

Every antisymmetric kernel on a two-point set satisfies this criterion.
Here triangular circulation means the sum of the net transfer coefficients
around a three-trait cycle. It can first occur with three traits. The criterion concerns the transfer kernel. Under the additional
recipient-independent competition assumption in
Section~\ref{sp:sec:potential-spectral}, it represents the frequency
dynamics by a normalized linear semigroup; the total mass still satisfies
a scalar nonlinear equation.

\begin{proposition}[A reference-dependent orthogonal decomposition]
\label{tg:projection}
For $\sigma\in\mathcal P(\mathcal X)$, set
\[
 h_\sigma(x)=\int\alpha(x,y)\sigma(dy),\qquad
 \beta_\sigma(x,y)=\alpha(x,y)-h_\sigma(x)+h_\sigma(y).
\]
Then $\sigma(h_\sigma)=0$, $\beta_\sigma$ is antisymmetric, and
$\beta_\sigma\sigma=0$ pointwise. Moreover, for every continuous $h$,
\begin{equation}
 \|\alpha-h(x)+h(y)\|_{L^2(\sigma\otimes\sigma)}^2
 =\|\beta_\sigma\|_{L^2(\sigma\otimes\sigma)}^2
   +2\|h-h_\sigma-\sigma(h)\|_{L^2(\sigma)}^2.
 \label{tg:orthogonal}
\end{equation}
If $\sigma$ has full support, $h_\sigma$ is the unique continuous
least-squares potential after imposing $\sigma(h)=0$.
\end{proposition}
\begin{proof}
Antisymmetry gives $\sigma(h_\sigma)=0$ and hence
$\beta_\sigma\sigma=h_\sigma-h_\sigma+\sigma(h_\sigma)=0$.
For any $k$,
\[
 \iint\beta_\sigma(x,y)[k(x)-k(y)]\,\sigma(dx)\sigma(dy)=0.
\]
Thus the two components are orthogonal. Finally,
\[
 \iint[k(x)-k(y)]^2\,\sigma(dx)\sigma(dy)
       =2\|k-\sigma(k)\|_{L^2(\sigma)}^2.
\]
Take $k=h-h_\sigma$. Full support turns equality almost everywhere
between continuous potentials into pointwise equality.
\end{proof}

For every probability $\nu$, this decomposition gives
\begin{equation}
 (a-\nu(a)+A\nu)\nu
 =
 \bigl[a+h_\sigma-\nu(a+h_\sigma)+\beta_\sigma\nu\bigr]\nu .
 \label{tg:absorb}
\end{equation}
The residual kernel $\beta_\sigma$ has the same triangular circulation
as $\alpha$. The potential part is incorporated into the trait-dependent
growth term, while $\beta_\sigma\nu$ retains the dependence on composition.

\subsection{Hamiltonian structure in the finite pure-transfer system}

For a finite trait set, let $A^{\mathsf T}=-A$ and consider
\[
 \dot q_i=q_i(Aq)_i,\qquad q_i>0,\qquad \sum_iq_i=1.
\]
In logarithmic coordinates $y_i=\log q_i$,
\begin{equation}
 \dot y=A\nabla H(y),\qquad H(y)=\sum_i e^{y_i}.
 \label{tg:hamiltonian}
\end{equation}
A constant antisymmetric matrix defines a Poisson bracket, so this is a
Hamiltonian system, possibly with a degenerate Poisson structure.
For $v\in\ker A$, the quantity $v\cdot y$ is conserved. In particular,
if $\pi>0$, $\sum_i\pi_i=1$ and $A\pi=0$, then
\[
 \mathcal H(\pi\mid q)=\sum_i\pi_i\log(\pi_i/q_i)
\]
is conserved. These identities explain why antisymmetry alone does not
give dissipation.

For the full finite frequency equation without mutation, write
$C=C_s+C_a$, with $C_s^{\mathsf T}=C_s$ and $C_a^{\mathsf T}=-C_a$.
At a fixed mass $N$, the selection and symmetric-competition part has
the replicator-gradient form generated by
\[
 \Phi_N(q)=a\cdot q-\frac N2q^{\mathsf T}C_s q.
\]
The corresponding frequency field has components
$q_i[\partial_i\Phi_N(q)-\sum_jq_j\partial_j\Phi_N(q)]$.
The matrix $A-NC_a$ supplies the remaining antisymmetric interaction.
Variation of $N$ couples these parts to the mass equation; the fixed-mass
potential $\Phi_N$ is not asserted to be a Lyapunov function for that
coupled system.

\section{Potential transfer and Perron convergence}
\label{sp:sec:potential-spectral}

Throughout this section the competition and transfer kernels satisfy
\begin{equation}
 C(x,y)=c(y),\qquad \alpha(x,y)=h(x)-h(y),
 \qquad c\in C(\mathcal X),\quad \min c>0,
 \label{sp:eq:potential-assumptions}
\end{equation}
where $h\in C(\mathcal X)$. Competition then imposes the same per-capita
loss on every recipient trait, so it cancels from the frequency equation.
The transfer contribution is $h-\nu(h)$ and can be combined with selection.
Set
\[
 s=r+h,\qquad a=r+pb,\qquad V=s+pb=a+h,
 \qquad \mathcal L\mu=s\mu+pB\mu=pQ\mu+V\mu.
\]
The bounded operator $\mathcal L$ generates a positive, uniformly continuous
semigroup on the Banach space of finite signed measures with its total
variation norm.  We use the full total variation norm, so that the distance
between two probabilities is at most $2$.

\begin{proposition}[Exact projective reduction]
\label{sp:prop:projective-reduction}
Under \eqref{sp:eq:potential-assumptions}, every nonzero solution has the form
\begin{equation}
 \nu_t=\frac{e^{t\mathcal L}u_0}
 {\bigl(e^{t\mathcal L}u_0\bigr)(\mathcal X)},\qquad
 N_t'=N_t\left[\int a\,d\nu_t-N_t\int c\,d\nu_t\right].
 \label{sp:eq:projective-reduction}
\end{equation}
If $\nu_t\to\nu_*$ in total variation, then
\begin{equation}
 u_t\longrightarrow N_*\nu_*,\qquad
 N_* =\frac{\int a\,d\nu_*}{\int c\,d\nu_*}.
 \label{sp:eq:potential-mass-limit}
\end{equation}
If the frequency convergence is exponential with exponent $\kappa>0$,
then the full convergence is exponential with any exponent
$0<\omega<\min\{\kappa,\min a\}$.
\end{proposition}

\begin{proof}
The original equation becomes
\[
 \dot u=\mathcal Lu-
 \left[\int c\,du+\int h\,d\nu\right]u.
\]
The last term is a scalar multiple of $u$.  Multiplication by the scalar
integrating factor therefore gives the first identity in
\eqref{sp:eq:projective-reduction}; the mass equation follows from the general
mass--frequency decomposition.
For the convergence claim let $I_t=N_t^{-1}$, $A_t=\int a\,d\nu_t$, and
$c_t=\int c\,d\nu_t$.  Then
\[
 I_t'=-A_tI_t+c_t.
\]
Here $A_t\ge\min a>0$, while $A_t\to A_*=\int a\,d\nu_*$ and
$c_t\to c_*=\int c\,d\nu_*$.  Variation of constants applied to
$I_t-c_*/A_*$ proves convergence.  If the coefficients converge
exponentially, the same formula gives the asserted rates, with a strict
inequality in $\omega$ covering the possible resonant case.
\end{proof}

The limiting mass in \eqref{sp:eq:potential-mass-limit} depends on the original
effective growth $a=r+pb$.  If $\lambda$ is the Perron eigenvalue of
$\mathcal L$, then $\lambda=\int(a+h)\,d\nu_*$, and consequently
$N_*=(\lambda-\int h\,d\nu_*)/\int c\,d\nu_*$.  This formula is invariant
under addition of a constant to $h$.

\subsection{A positive adjoint eigenfunction and a Doob transform}

A positive adjoint eigenfunction identifies a weighted mass that grows
at a single exponential rate under the linear semigroup. Dividing out
that growth and changing the weight produces a mass-preserving process.
A common reset for the transformed process then yields contraction.
Conservative transforms of this kind are used in
\cite{BansayeCloezGabriel2020,BansayeEtAl2022}; the next result gives
explicit constants for the bounded mutation operator considered here.

\begin{theorem}[Quantitative convergence from an adjoint eigenfunction]
\label{sp:thm:doob-positive-eigenfunction}
Assume $p>0$ and
\begin{equation}
 m(x,\cdot)\ge\eta q(\cdot)\quad(x\in\mathcal X)
 \label{sp:eq:spectral-minorization}
\end{equation}
for a probability $q$ and $\eta>0$.  Suppose that a bounded Borel function
$\psi$ and a real number $\lambda$ satisfy
\begin{equation}
 0<\psi_-:=\inf\psi\le\sup\psi=:\psi_+<\infty,
 \qquad \mathcal L^*\psi=\lambda\psi
 \quad\hbox{pointwise on }\mathcal X.
 \label{sp:eq:spectral-adjoint}
\end{equation}
Put
\[
 \theta=p\eta\min b,
 \qquad \kappa_\psi=\theta\frac{\int\psi\,dq}{\psi_+}.
\]
Then there is a unique probability eigenmeasure $\nu_*$ of
$\mathcal L$, and its eigenvalue is $\lambda$.  More precisely, there is a positive measure $\gamma$ with
$\int\psi\,d\gamma=1$ such that
\begin{equation}
 \left\|e^{-\lambda t}e^{t\mathcal L}\mu
       -\left(\int\psi\,d\mu\right)\gamma\right\|_{\rm TV}
 \le \frac{e^{-\kappa_\psi t}}{\psi_-}
 \left\|\psi\mu-\left(\int\psi\,d\mu\right)\pi\right\|_{\rm TV},
 \label{sp:eq:weighted-aeg}
\end{equation}
where $\pi=\psi\gamma$ is a probability.  For every nonzero $\mu\ge0$,
\begin{equation}
 \left\|
 \frac{e^{t\mathcal L}\mu}{(e^{t\mathcal L}\mu)(\mathcal X)}-\nu_*
 \right\|_{\rm TV}
 \le 4\frac{\psi_+}{\psi_-}e^{-\kappa_\psi t},
 \qquad \nu_* =\frac{\gamma}{\gamma(\mathcal X)}.
 \label{sp:eq:normalized-aeg}
\end{equation}
The full population converges to \eqref{sp:eq:potential-mass-limit}.
\end{theorem}

\begin{proof}
Define, on finite measures,
\[
 P_t\zeta=\psi\,e^{-\lambda t}e^{t\mathcal L}(\zeta/\psi).
\]
The adjoint eigenfunction identity implies that $P_t$ preserves mass.
Its jump-rate kernel is
\begin{equation}
 k_\psi(x,dy)=p b(x)\frac{\psi(y)}{\psi(x)}m(x,dy).
 \label{sp:eq:doob-rates}
\end{equation}
Indeed, its total jump rate is
$pb(x)\int\psi(y)m(x,dy)/\psi(x)=\lambda-s(x)$, so the diagonal term
is precisely the negative of this rate.  Let
$q_\psi(dy)=\psi(y)q(dy)/\int\psi\,dq$.  The lower bound
\[
 k_\psi(x,dy)\ge\kappa_\psi q_\psi(dy)
\]
allows us to subtract a common reset generator.  The remainder is a
Markov generator.  On the subspace of measures of zero total mass,
the reset generator is $-\kappa_\psi I$, and hence
\[
 \|P_t\zeta-P_t\widetilde\zeta\|_{\rm TV}
 \le e^{-\kappa_\psi t}\|\zeta-\widetilde\zeta\|_{\rm TV}
\]
for probabilities $\zeta,\widetilde\zeta$.
The complete metric space of probabilities therefore has a unique fixed
point for $P_1$.  Commutation with $P_t$ shows that this fixed point,
denoted by $\pi$, is invariant for every $P_t$.
Conjugating the contraction gives \eqref{sp:eq:weighted-aeg}.
For $\mu\ge0$, its right-hand side is at most
$2\psi_-^{-1}(\int\psi\,d\mu)e^{-\kappa_\psi t}$, while
\[
 (e^{-\lambda t}e^{t\mathcal L}\mu)(\mathcal X)
 \ge\psi_+^{-1}\int\psi\,d\mu.
\]
The elementary normalization estimate
$\|v/v(\mathcal X)-w/w(\mathcal X)\|_{\rm TV}
\le2\|v-w\|_{\rm TV}/v(\mathcal X)$ proves
\eqref{sp:eq:normalized-aeg}.
Finally, if $\widetilde\gamma\ge0$ is any nonzero eigenmeasure with
eigenvalue $\widetilde\lambda$, pairing with $\psi$ yields
$(\widetilde\lambda-\lambda)\int\psi\,d\widetilde\gamma=0$.
Thus $\widetilde\lambda=\lambda$, and the normalized convergence identifies
$\widetilde\gamma$ up to scale.
\end{proof}

No Feller assumption is needed in this theorem.  If the kernel is Feller,
one may seek $\psi$ in $C(\mathcal X)$; for a merely measurable kernel,
the appropriate space in \eqref{sp:eq:spectral-adjoint} is $B_b(\mathcal X)$.
The two-sided bound on $\psi$ makes the weighted and ordinary total
variation norms equivalent. At the spectral edge in the rank-one examples
below, no strictly positive bounded adjoint eigenfunction exists.

\subsection{A coefficient condition that constructs the eigenfunction}

\begin{theorem}[Mixing stronger than the oscillation of the linear potential]
\label{sp:thm:spectral-oscillation}
Assume \eqref{sp:eq:spectral-minorization}, and put
\[
 \theta=p\eta\min b,\qquad V=r+h+pb.
\]
If
\begin{equation}
 \theta>\operatorname{osc}(V):=\sup V-\inf V,
 \label{sp:eq:spectral-oscillation-condition}
\end{equation}
then the hypotheses of Theorem~\ref{sp:thm:doob-positive-eigenfunction}
hold.  They can be realized with
\[
 \inf V\le\lambda\le\sup V,\qquad
 \frac1{\lambda-\inf V+\theta}\le\psi(x)
 \le\frac1{\lambda-\sup V+\theta},\qquad
 \theta\int\psi\,dq=1.
\]
Consequently
\begin{equation}
 \kappa_\psi=\frac1{\psi_+}
 \ge\theta+\lambda-\sup V
 \ge\theta-\operatorname{osc}(V)>0.
 \label{sp:eq:spectral-explicit-rate}
\end{equation}
In particular, the population has a unique nonzero equilibrium, which
attracts every nonzero initial measure in total variation.
\end{theorem}

\begin{proof}
Let $\Pi_q\mu=q\mu(\mathcal X)$ and set
\[
 R=pQ-\theta(\Pi_q-I),\qquad T=R+(V-\theta)I.
\]
The kernel $pb(x)m(x,dy)-\theta q(dy)$ is nonnegative and has total
mass $pb(x)-\theta$.  Thus $R$ is a bounded Markov generator, and
\[
 \mathcal L=T+\theta\Pi_q.
\]
Positivity and comparison give
\[
 e^{(\inf V-\theta)t}\le e^{tT^*}1(x)
 \le e^{(\sup V-\theta)t}.
\]
For $z>\sup V-\theta$, define
\[
 \psi_z=(z-T^*)^{-1}1
 =\int_0^\infty e^{-zt}e^{tT^*}1\,dt,
 \qquad F(z)=\theta\int\psi_z\,dq.
\]
The function $F$ is continuous and strictly decreasing.  Moreover,
\[
 \frac\theta{z-\inf V+\theta}
 \le F(z)\le
 \frac\theta{z-\sup V+\theta}.
\]
Condition~\eqref{sp:eq:spectral-oscillation-condition} places the interval
$[\inf V,\sup V]$ inside the domain of this resolvent.  Its endpoints
satisfy $F(\inf V)\ge1\ge F(\sup V)$, including the constant-potential
case in which the endpoints coincide.  There is therefore a unique
$\lambda$ in this interval with $F(\lambda)=1$.
Set $\psi=\psi_\lambda$.  Then
\[
 \mathcal L^*\psi=T^*\psi+\theta\int\psi\,dq
 =\lambda\psi-1+1=\lambda\psi.
\]
The stated bounds follow from the comparison estimate.  They imply
strict positivity and boundedness.  If $m$ is Feller, $T^*$ acts boundedly
on $C(\mathcal X)$, and its resolvent preserves that space; otherwise
the same construction takes place in $B_b(\mathcal X)$.
Finally, the rate follows from Theorem~\ref{sp:thm:doob-positive-eigenfunction}
and the normalization $\theta q(\psi)=1$.
\end{proof}

This theorem does not require compactness of the mutation operator.
The operator-norm estimate \eqref{sp:eq:weighted-aeg} gives convergence
to a rank-one projection, hence a simple isolated eigenvalue and a spectral
gap on the measure space.  The estimate is sufficient rather than
necessary: the exact rank-one threshold in the next section can yield a
positive gap even when \eqref{sp:eq:spectral-oscillation-condition} fails.

\begin{corollary}[Finite traits and irreducible mutation]
\label{sp:cor:finite-perron}
Suppose $\mathcal X=\{1,\ldots,n\}$,
$C_{ij}=c_j>0$, $\alpha_{ij}=h_i-h_j$, and $p>0$.
Assume that the mutation matrix is irreducible, equivalently that
$B_{ij}=b_jm(j,\{i\})$ is irreducible.  Let
\[
 L=\operatorname{diag}(r+h)+pB.
\]
Then $L$ has a simple Perron eigenvalue $\lambda$ and a unique positive
right eigenvector $\nu_*$ normalized by $\sum_i\nu_{*,i}=1$.
There are constants $K,\gamma>0$, depending only on the coefficients,
such that every nonzero nonnegative initial measure satisfies
\[
 \|\nu_t-\nu_*\|_1\le K e^{-\gamma t}.
\]
The full population has the unique nonzero equilibrium
\begin{equation}
 u_*=N_*\nu_*,\qquad
 N_*=
 \frac{\sum_i(r_i+pb_i)\nu_{*,i}}{\sum_i c_i\nu_{*,i}}
 =\frac{\lambda-\sum_i h_i\nu_{*,i}}{\sum_i c_i\nu_{*,i}},
 \label{sp:eq:finite-perron-mass}
\end{equation}
and every nonzero initial measure converges to it exponentially.
No one-step minorization or oscillation condition is required.
\end{corollary}

\begin{proof}
Since $b_i>0$, multiplication of the columns of the mutation matrix
by $b_i$ preserves its directed graph.  Thus $L$ is an irreducible
Metzler matrix.  A sufficiently large scalar shift makes $L$ a
nonnegative irreducible matrix with positive diagonal, so the
Perron--Frobenius theorem gives positive right and left eigenvectors
$\nu_*,\psi$, with $\psi^\top\nu_*=1$, and a strictly dominant
real eigenvalue $\lambda$.  Equivalently, $e^{tL}$ is strictly positive
for every $t>0$.  The finite-dimensional spectral decomposition gives
\[
 e^{-\lambda t}e^{tL}=\nu_*\psi^\top+O(e^{-\gamma t})
\]
in operator norm for some $\gamma>0$.  In dimension one the same
identity is exact.  For a nonnegative vector $v$, one has
$\psi^\top v\ge(\min_i\psi_i)\|v\|_1$; moreover,
\[
 \|e^{-\lambda t}e^{tL}v\|_1
 \ge\frac{\psi^\top v}{\max_i\psi_i}.
\]
Normalization therefore gives the frequency estimate uniformly over
nonzero nonnegative $v$.  Proposition~\ref{sp:prop:projective-reduction}
proves the full convergence and the first expression for $N_*$.
Summing $L\nu_*=\lambda\nu_*$ gives
$\lambda=\sum_i(r_i+h_i+pb_i)\nu_{*,i}$, proving the second expression.
Every nonzero equilibrium has a stationary frequency, so the same
frequency convergence establishes uniqueness of the full equilibrium.
\end{proof}

\section{Rank-one mutation, spectral thresholds, and condensation}
\label{sp:sec:rank-one-condensation}

Assume \eqref{sp:eq:potential-assumptions}, let $b\equiv b_0>0$, and suppose
\begin{equation}
 m(x,\cdot)=q(\cdot),\qquad \operatorname{supp}q=\mathcal X,
 \qquad k=pb_0>0.
 \label{sp:eq:rank-one-mutation}
\end{equation}
Then
\[
 \mathcal L\mu=s\mu+kq\mu(\mathcal X).
\]
Define
\begin{equation}
 M=\max_{\mathcal X}s,\qquad g=M-s,\qquad
 K=\{x:g(x)=0\},\qquad
 \rho=k\int_{\mathcal X}\frac1g\,dq\in(0,\infty],
 \label{sp:eq:condensation-parameter}
\end{equation}
where $1/g=+\infty$ on $K$. Thus $K$ is the maximizing set of the linear
potential $s=r+h$, and $M$ is the upper spectral edge of multiplication
by $s$. In particular, $\rho<\infty$ implies $q(K)=0$.
The support assumption on $q$ excludes positive eigenmeasures with an
eigenvalue below $M$.

At eigenvalue $M$, the stationary equation requires $q(K)=0$ and
prescribes the measure $kg^{-1}q$ off $K$. When $q(K)=0$, this part has
mass $\rho$. If $\rho<1$, the remaining mass
$1-\rho$ must lie on $K$ and is singular with respect to $q$; this is the
condensate. If $\rho>1$, normalization instead requires an eigenvalue
strictly above $M$. The following theorem makes this distinction precise.

\begin{theorem}[All stationary frequencies in the rank-one model]
\label{sp:thm:rank-one-stationary-classification}
Under \eqref{sp:eq:rank-one-mutation}, the stationary probabilities of the
normalized semigroup are exactly the following.
\begin{enumerate}
 \item If $\rho>1$, there is a unique $\lambda>M$ satisfying
 \begin{equation}
  k\int\frac{q(dx)}{\lambda-s(x)}=1.
  \label{sp:eq:rank-one-characteristic}
 \end{equation}
 The unique stationary probability is
 \begin{equation}
  \nu_*(dx)=\frac{k}{\lambda-s(x)}q(dx).
  \label{sp:eq:rank-one-supercritical-profile}
 \end{equation}
 \item If $\rho=1$, the unique stationary probability is
 $\nu_*=kg^{-1}q$, and its eigenvalue is $M$.
 \item If $\rho<1$, the stationary probabilities form the family
 \begin{equation}
  \nu_\zeta=kg^{-1}q+(1-\rho)\zeta,
  \qquad \zeta\in\mathcal P(K),
  \label{sp:eq:rank-one-condensed-family}
 \end{equation}
 and every member has eigenvalue $M$.
\end{enumerate}
Every such frequency gives precisely one nonzero equilibrium of the full
population equation, with mass
$\int(r+k)\,d\nu/\int c\,d\nu$.
\end{theorem}

\begin{proof}
A stationary probability is equivalent to
$\mathcal L\nu=\lambda\nu$ for some real $\lambda$.  Thus
\begin{equation}
 (\lambda-s)\nu=kq.
 \label{sp:eq:rank-one-eigenmeasure}
\end{equation}
If $\lambda<M$, the nonempty open set $\{s>\lambda\}$ has positive
$q$-mass, contradicting the signs in \eqref{sp:eq:rank-one-eigenmeasure}.
For $\lambda>M$, normalization is exactly
\eqref{sp:eq:rank-one-characteristic}.  Its left side is strictly decreasing,
tends to zero at infinity, and tends to $\rho$ as $\lambda\downarrow M$.
This proves the first case and excludes such a root when $\rho\le1$.
For $\lambda=M$, equation~\eqref{sp:eq:rank-one-eigenmeasure} fixes
$\nu|_{\mathcal X\setminus K}=kg^{-1}q$ and leaves a nonnegative measure
on $K$.  Normalization fixes its mass to $1-\rho$, proving the remaining
cases.  The full equilibrium statement follows from
Proposition~\ref{sp:prop:projective-reduction}.
\end{proof}

For a single maximizer and a mutation density, this threshold is the
continuous-time house-of-cards threshold studied in
\cite{CloezGabriel2024}.  The proof above applies directly to compact
spaces and arbitrary full-support mutation measures, and records the
freedom on an entire maximizing set. The following results establish
global convergence when $\rho>1$ and identify the selected condensate
when $\rho<1$ and $u_0(K)>0$.

\begin{corollary}[The separated eigenvalue regime]
\label{sp:cor:rank-one-exponential}
If $\rho>1$, every nonzero initial measure satisfies
\begin{equation}
 \|\nu_t-\nu_*\|_{\rm TV}
 \le4\frac{\lambda-\min s}{\lambda-M}
 e^{-(\lambda-M)t}.
 \label{sp:eq:rank-one-exponential-rate}
\end{equation}
Consequently the full population has a unique nonzero equilibrium,
globally attracting in total variation.
\end{corollary}

\begin{proof}
Take $\psi(x)=(\lambda-s(x))^{-1}$.  Equation
\eqref{sp:eq:rank-one-characteristic} gives $kq(\psi)=1$, and
\[
 \mathcal L^*\psi=s\psi+kq(\psi)=\lambda\psi.
\]
The transformed process jumps with rate $\lambda-s(x)$ and destination
law $\nu_*$.  Its common reset rate is $\lambda-M$.  The result is
Theorem~\ref{sp:thm:doob-positive-eigenfunction} with
$\psi_+/\psi_-=(\lambda-\min s)/(\lambda-M)$.
\end{proof}

\subsection{Initial mass on the maximizing set selects the condensate}

\begin{theorem}[Total variation convergence in the condensed regime]
\label{sp:thm:condensate-selection}
Suppose $\rho<1$ and let $u_0\ge0$ be finite and nonzero.  Set
$A_0=u_0(K)$.  If $A_0>0$, then
\begin{equation}
 \nu_t\longrightarrow
 \frac{k}{g}q+(1-\rho)\frac{u_0|_K}{A_0}
 \quad\hbox{in total variation}.
 \label{sp:eq:condensate-selection-limit}
\end{equation}
In fact, the unnormalized semigroup satisfies
\begin{equation}
 e^{-Mt}e^{t\mathcal L}u_0
 \longrightarrow u_0|_K+\frac{kA_0}{1-\rho}\frac qg
 \quad\hbox{in total variation}.
 \label{sp:eq:condensate-linear-limit}
\end{equation}
If $u_0(K)=0$, the left side of \eqref{sp:eq:condensate-linear-limit}
converges to zero in total variation, and the finite-time frequency
assigns zero mass to $K$.  Hence it cannot converge in total variation
to any probability in \eqref{sp:eq:rank-one-condensed-family}.
\end{theorem}

\begin{proof}
Put $v_t=e^{-Mt}e^{t\mathcal L}u_0$ and $Z_t=v_t(\mathcal X)$.  The
variation-of-constants formula is
\begin{equation}
 v_t(dx)=e^{-g(x)t}u_0(dx)
 +kq(dx)\int_0^t e^{-g(x)(t-s)}Z_s\,ds.
 \label{sp:eq:condensation-duhamel}
\end{equation}
Consequently
\[
 Z=a_0+K_0*Z,\qquad
 a_0(t)=\int e^{-gt}\,du_0,\qquad
 K_0(t)=k\int e^{-gt}\,dq.
\]
Here $a_0(t)\to A_0$ and $\|K_0\|_{L^1(0,\infty)}=\rho<1$.
The resolvent
$R_0=\sum_{n\ge1}K_0^{*n}$ belongs to $L^1(0,\infty)$ and has norm
$\rho/(1-\rho)$.  Thus
\[
 Z=a_0+R_0*a_0,\qquad
 \sup_{t\ge0}Z_t\le\frac{u_0(\mathcal X)}{1-\rho},\qquad
 Z_t\longrightarrow\frac{A_0}{1-\rho}.
\]
The final limit follows by dominated convergence in the convolution.
The first term of \eqref{sp:eq:condensation-duhamel} converges in total
variation to $u_0|_K$.  For $g(x)>0$, the integral in its second term
converges to $A_0/((1-\rho)g(x))$ and is bounded by
$u_0(\mathcal X)/((1-\rho)g(x))$.  Since $g^{-1}\in L^1(q)$,
dominated convergence gives \eqref{sp:eq:condensate-linear-limit}.
If $A_0>0$, normalization proves \eqref{sp:eq:condensate-selection-limit}.
If $A_0=0$, the linear limit is zero.  Moreover, $q(K)=0$ and
\eqref{sp:eq:condensation-duhamel} give $v_t(K)=u_0(K)=0$.  Every
$\nu_\zeta$ has mass $1-\rho$ on $K$, so
\[
 \|\nu_t-\nu_\zeta\|_{\rm TV}\ge2(1-\rho)
 \quad(t\ge0).
\]
\end{proof}

The condition $u_0(K)>0$ permits several maximizers and determines the
relative condensate weights exactly.  It also identifies why normalization
requires additional analysis when $u_0(K)=0$: both the numerator and the
normalizing mass in the shifted linear evolution tend to zero.
In the single-maximizer density setting, \cite{CloezGabriel2024}
establishes general condensed behavior in Ces\`aro mean and explicitly
distinguishes this from convergence without time averaging.  We do not
extend that theorem to arbitrary maximizing sets here.

\subsection{Adjoint weights and convergence rates at the spectral edge}

\begin{proposition}[Failure of a positive bounded adjoint weight]
\label{sp:prop:edge-no-positive-weight}
Suppose $\rho\le1$.  Every bounded nonnegative Borel function satisfying
$\mathcal L^*\psi=M\psi$ vanishes on $\mathcal X\setminus K$.
Consequently there is no strictly positive bounded adjoint eigenfunction.
If $\psi$ is required to be continuous, the only nonnegative solution is
$\psi=0$.
\end{proposition}

\begin{proof}
The eigenfunction equation is
$g(x)\psi(x)=k\int\psi\,dq$.  At any point of the nonempty set $K$,
it implies $q(\psi)=0$.  Hence $g\psi=0$, proving the support assertion.
For continuous $\psi\ge0$, full support of $q$ and $q(\psi)=0$ imply
$\psi=0$ everywhere. Finally, pairing any strictly positive bounded
adjoint eigenfunction with a stationary probability from
Theorem~\ref{sp:thm:rank-one-stationary-classification} forces its
eigenvalue to equal $M$, so the preceding argument excludes it.
\end{proof}

\begin{proposition}[An algebraic lower bound at criticality]
\label{sp:prop:critical-rate-obstruction}
Suppose $\rho=1$, choose $x_*\in K$, and take $\nu_0=\delta_{x_*}$.
Let $G=\max g>0$.  For the unique critical equilibrium $\nu_*=kg^{-1}q$,
\begin{equation}
 \|\nu_t-\nu_*\|_{\rm TV}\ge\frac2{1+Gt}
 \qquad(t\ge0).
 \label{sp:eq:critical-algebraic-lower-bound}
\end{equation}
Thus no theorem asserting exponential convergence for every initial
measure can hold at this threshold.
\end{proposition}

\begin{proof}
For $v_t=e^{-Mt}e^{t\mathcal L}\delta_{x_*}$, formula
\eqref{sp:eq:condensation-duhamel} gives $v_t(K)=1$.
The quantity
\[
 W_t=\int_{\mathcal X\setminus K}\frac1g\,dv_t
\]
is finite on bounded time intervals because $\int g^{-1}\,dq=1/k$.
To justify its differentiation without using an unbounded test function,
define
\[
 K_0(t)=k\int e^{-gt}\,dq,\qquad
 \widetilde K_0(t)=k\int g^{-1}e^{-gt}\,dq.
\]
The integral formula gives $Z=1+K_0*Z$ and
$W=\widetilde K_0*Z$.  The function $\widetilde K_0$ is continuously
differentiable, with $\widetilde K_0(0)=1$ and
$\widetilde K_0'=-K_0$.  Consequently
\[
 W_t'=Z_t-(K_0*Z)(t)=1.
\]
Therefore $W_t=t$ and
$Z_t=1+v_t(\mathcal X\setminus K)\le1+GW_t=1+Gt$.
Since $\nu_*(K)=0$ and $\nu_t(K)=1/Z_t$, the total variation distance
is at least $2/Z_t$, which proves the claim.
\end{proof}

\begin{example}[An explicit compact-trait threshold]
\label{sp:ex:power-fitness-threshold}
Let $\mathcal X=[0,1]$, $q(dx)=dx$, $b\equiv2$, $d(x)=x^\beta$ with
$0<\beta<1$, $C\equiv c>0$, and $\alpha=0$.  Then
$r=2-x^\beta>0$, $k=2p$, and
\[
 \rho=\frac{2p}{1-\beta},\qquad p_c=\frac{1-\beta}{2}.
\]
For $p>p_c$ there is a unique nonzero equilibrium, and every nonzero initial measure
converges to it exponentially in total variation.  For $p=p_c$ the
stationary frequency is
$(1-\beta)x^{-\beta}\,dx$; the initial frequency $\delta_0$ yields the lower bound
$2/(1+t)$ in \eqref{sp:eq:critical-algebraic-lower-bound}.
For $0<p<p_c$, the unique stationary frequency is
\[
 \nu_* =2p x^{-\beta}\,dx+
 \left(1-\frac{2p}{1-\beta}\right)\delta_0,
 \qquad u_* =\frac2c\nu_*.
\]
It attracts in total variation every initial measure having positive
mass at $0$.  For initial measures with zero mass at $0$, total variation
convergence to this equilibrium is impossible.  This example separates
equilibrium uniqueness, spectral separation, and convergence topology
within one family satisfying all the original coefficient assumptions.
\end{example}

\begin{example}[A continuum of equilibria under complete reset mutation]
Let $\mathcal X=[0,1]$, $q(dx)=dx$, $b\equiv2$, $C\equiv c>0$,
$\alpha=0$, and $r(x)=2-\sqrt{x(1-x)}$.  Then
$K=\{0,1\}$ and
\[
 \rho=k\int_0^1\frac{dx}{\sqrt{x(1-x)}}=\pi k,
 \qquad k=2p.
\]
For $0<p<1/(2\pi)$, all stationary frequencies are
\[
 \nu_\xi(dx)=\frac{k}{\sqrt{x(1-x)}}\,dx
 +(1-\pi k)\bigl[\xi\delta_0+(1-\xi)\delta_1\bigr],
 \qquad 0\le\xi\le1,
\]
and the corresponding equilibrium mass is $2/c$.
If $u_0(\{0,1\})>0$, Theorem~\ref{sp:thm:condensate-selection} selects
$\xi=u_0(\{0\})/u_0(\{0,1\})$.
Thus full support of a parent-independent mutation law does not imply
uniqueness of the equilibrium or independence from the initial measure.
\end{example}

\section{Convergence through a common reference distribution}
\label{ce:section}

The competition form acting on signed perturbations is
\[
 \mathcal C(\sigma)=\iint C(x,y)\,\sigma(dx)\sigma(dy).
\]
It depends only on the symmetric part of $C$. Pointwise positivity of
$C$ does not imply nonnegativity of this form: the matrix
$\left(\begin{smallmatrix}1&2\\2&1\end{smallmatrix}\right)$ has value $-2$
on $(1,-1)$. Positive competition forms and relative entropy are used
in pure-selection convergence theory \cite{JabinRaoul2011}.

Here the reference distribution is stationary for conservative mutation
and makes both the competition potential and the combined selection--transfer
potential constant across traits. These balances cancel the linear terms
in the entropy derivative for every total mass. The remaining competition
form is nonnegative, and a mutation reset supplies strict entropy decay.

\begin{theorem}[A common-reference entropy criterion]\label{ce:main}
Assume $p>0$. Suppose that there are $\pi\in\mathcal P(\mathcal X)$ and
constants $a_*,c_*>0$ such that
\begin{equation}
 Q\pi=0,\qquad C\pi(x)=c_*,\qquad a(x)+A\pi(x)=a_*
 \quad(x\in\mathcal X).
 \label{ce:balance}
\end{equation}
Assume also that
\begin{equation}
 \mathcal C(\sigma)\geq0
 \quad\hbox{if $\sigma(\mathcal X)=0$},\qquad
 m(x,\cdot)\geq\eta\pi(\cdot)\quad(x\in\mathcal X)
 \label{ce:conditions}
\end{equation}
for every finite signed measure $\sigma$ and some $\eta>0$. Then
\[
 u_*=\frac{a_*}{c_*}\pi
\]
is the unique nonzero stationary measure and attracts every nonzero
initial measure in total variation.

More precisely, put $\theta=p\eta b_-$. For every $t\geq s>0$,
\begin{equation}
 \begin{split}
 \mathcal H(\pi\mid\nu_t)
 &\leq e^{-\theta(t-s)}\mathcal H(\pi\mid\nu_s),\\
 \|\nu_t-\pi\|_{\mathrm{TV}}
 &\leq \sqrt{2\mathcal H(\pi\mid\nu_s)}\,e^{-\theta(t-s)/2}.
 \end{split}
 \label{ce:rate}
\end{equation}
The entropy on the right is finite. Population convergence is exponential
with any rate $0<\omega<\min\{\theta/2,a_-\}$ after a positive initial time.
Neither a bound on the magnitude of $\alpha$ nor a Feller assumption
is required.
\end{theorem}

\begin{proof}
Antisymmetry gives $\pi(A\pi)=0$, so $\pi(a)=a_*$.
Substitution in the mass and frequency equations verifies stationarity.

Let $w=\nu-\pi$. The contribution of the multiplicative frequency field to the entropy derivative is
\begin{align}
 \left.\frac d{dt}\mathcal H(\pi\mid\nu)\right|_{\rm mult}
 &=\langle a-NC\nu+A\nu,w\rangle \nonumber\\
 &=\langle a+A\pi-NC\pi,w\rangle-N\mathcal C(w)
 =-N\mathcal C(w)\leq0.
 \label{ce:identity}
\end{align}
The first equality uses the conservative rewriting: the multiplicative
frequency field is the potential $a-NC\nu+A\nu$ minus its $\nu$-average.
This potential includes the growth correction $pb$ from mutation. In the second equality
$\langle Aw,w\rangle=0$. Conditions \eqref{ce:balance} remove the remaining
linear term for every value of $N$.

By Lemma~\ref{ct:reset}, the mutation semigroup contracts
$\mathcal H(\pi\mid\cdot)$ at rate $\theta$. Its infinitesimal entropy
dissipation is therefore at least $\theta\mathcal H(\pi\mid\nu)$.
Together with \eqref{ce:identity}, this yields
\[
 \frac d{dt}\mathcal H(\pi\mid\nu_t)
 \leq-\theta\mathcal H(\pi\mid\nu_t)
\]
and the first inequality in \eqref{ce:rate}.

We justify the calculation for arbitrary initial measures.
The positive gain in the frequency equation is $pB\nu_t\geq\theta\pi$.
The remaining multiplication coefficient is bounded below along each
bounded mass trajectory. Variation of constants gives, for each $s>0$,
a constant $c_s>0$ such that $\nu_t\geq c_s\pi$ for all $t\geq s$.
Thus $\mathcal H(\pi\mid\nu_t)\leq-\log c_s<\infty$.
Lebesgue projection relative to $\pi$ and the integrated logarithmic
chain rule justify \eqref{ce:identity} and the mutation derivative.
The component singular with respect to $\pi$ remains part of the
probability measure $\nu_t$ throughout this calculation.
Pinsker's inequality gives the second estimate.

Finally, $I=N^{-1}$ satisfies
\[
 I'=-\nu(a)I+\bar C(\nu).
\]
Its coefficients converge exponentially to $a_*$ and $c_*$, while
$\nu(a)\geq a_->0$. Variation of constants proves the population estimate,
including the strict rate inequality at resonance. Any stationary nonzero
measure must have the same limit, which proves uniqueness.
\end{proof}

\begin{example}[Arbitrarily strong circulation]\label{ce:large-circulation}
Take constant $b,r>0$ with $r\leq b$, $p>0$, $m(x,\cdot)=\pi$,
and $f\in C(\mathcal X)$. Set
\[
 C(x,y)=c_0+\varepsilon f(x)f(y),\qquad
 \pi(f)=0,\qquad \varepsilon\geq0,\qquad
 c_0>\varepsilon\|f\|_\infty^2.
\]
Let $v,w$ be continuous functions of $\pi$-mean zero, and set
\[
 \alpha(x,y)=L[v(x)w(y)-w(x)v(y)].
\]
Then $Q\pi=0$, $C\pi=c_0$, $A\pi=0$, and
$\mathcal C(\sigma)=\varepsilon(\sigma(f))^2$ for zero-mass $\sigma$.
Theorem~\ref{ce:main} applies for every $L\in\mathbb R$.
The exponential frequency rate is independent of $L$.
The nonnegative rate $\tau=\max\{\alpha,0\}$ realizes this flux.
\end{example}

The hypotheses require a mutation-invariant probability measure that
also satisfies the two ecological balance identities in
\eqref{ce:balance}. Irreducibility of mutation alone does not ensure
these identities. The next criterion starts from a stationary population
and an adjoint eigenfunction of its frozen operator.

\section{Adjoint-weighted entropy and convergence}
\label{we:section}

The general relative entropy method uses a positive adjoint eigenelement
to weight the entropy relative to a stationary solution; see
\cite{MichelMischlerPerthame2005}. Here a stationary population determines
a frozen linear operator. When its adjoint has a positive eigenfunction
bounded above and away from zero, the method applies to the frozen
dynamics. The nonlinear remainder contributes a quadratic form that
includes the effect of normalizing horizontal transfer.

\subsection{The frozen operator and its conservative transform}

Write \(b_-=\min_{\mathcal X}b>0\).  For a nonzero positive measure \(u\), write
\[
 N=u(\mathcal X),\qquad \nu=u/N,\qquad
 h_u=r-Cu+A\nu.
\]
Let \(u_*\) be a nonzero stationary measure, and put
\[
 N_*=u_*(\mathcal X),\qquad \nu_*=u_*/N_*,
 \qquad h_*=r-Cu_*+A\nu_*.
\]
The frozen operator is
\begin{equation}
 \mathcal L_*\mu=h_*\mu+pB\mu,
 \qquad \mathcal L_*u_*=0.
 \label{we:eq-frozen}
\end{equation}
We assume that there is a bounded Borel function \(\psi\) such that
\begin{equation}
 0<\psi_-\leq\psi(x)\leq\psi_+<\infty,\qquad
 h_*(x)\psi(x)+p b(x)\int_{\mathcal X}\psi(y)m(x,dy)=0
 \quad(x\in\mathcal X).
 \label{we:eq-adjoint}
\end{equation}
This is a pointwise adjoint equation on the entire trait space.
An adjoint equation only on the support of \(u_*\) is insufficient for
initial measures charging traits outside that support.

Set
\[
 Z=\int\psi\,du_*,\qquad
 \varphi=\frac{\psi u_*}{Z}.
\]
Multiplication by \(\psi\) conjugates \(\mathcal L_*\) to the
conservative generator
\begin{equation}
 G\lambda=\psi\mathcal L_*(\psi^{-1}\lambda).
 \label{we:eq-doob}
\end{equation}
Its jump-rate kernel is
\begin{equation}
 k(y,dx)=p\,b(y)\frac{\psi(x)}{\psi(y)}m(y,dx).
 \label{we:eq-rate}
\end{equation}
Indeed, its total outgoing rate at \(y\) equals \(-h_*(y)\) by
\eqref{we:eq-adjoint}.  In particular, \(G\) preserves mass and
\(G\varphi=0\).

For \(p>0\), condition \eqref{we:eq-adjoint} implies
\begin{equation}
 h_*(x)\leq-pb_-\frac{\psi_-}{\psi_+}<0
 \quad(x\in\mathcal X).
 \label{we:eq-local-loss}
\end{equation}
Thus an adjoint function bounded above and away from zero is a substantive
spectral condition.  It can fail at a spectral edge supporting a
condensed equilibrium.

\begin{corollary}[A sufficient condition for the adjoint function]
\label{we:cor-adjoint-check}
Given a stationary \(u_*\), define
\[
 V_*=h_*+pb=a-Cu_*+A\nu_*,
 \qquad \mathcal L_*=pQ+V_*.
 \]
Suppose \(m(x,\cdot)\geq\eta q(\cdot)\) for a probability measure \(q\)
and some \(\eta>0\),
and
\[
 \theta=p\eta b_->\operatorname{osc}(V_*).
 \]
Then \eqref{we:eq-adjoint} has a bounded Borel solution bounded away
from zero.  If \(m\) is Feller, the solution constructed in this way
is continuous.
\end{corollary}
\begin{proof}
The resolvent construction in
Theorem~\ref{sp:thm:spectral-oscillation} uses only boundedness of the
potential and the mutation minorization.  Applied to the frozen
operator \(pQ+V_*\), it gives a positive bounded adjoint eigenfunction
\(\psi\) and a real eigenvalue \(\lambda\).
Pairing its pointwise eigenfunction equation with \(u_*\) yields
\[
 \lambda\int\psi\,du_*
 =\int(\mathcal L_*^*\psi)\,du_*
 =\int\psi\,d(\mathcal L_*u_*)=0.
 \]
The integral is strictly positive, so \(\lambda=0\).
The construction takes place in \(B_b(\mathcal X)\); under the
Feller assumption it preserves \(C(\mathcal X)\).
\end{proof}

\subsection{The exact nonlinear entropy identity}

An entropy for the population measure must account for changes in both
composition and total mass. We therefore use relative entropy for finite
measures rather than normalizing the population at the outset.
For probability measures, \(\mathcal H(\rho\mid\mu)\) denotes the
usual relative entropy \(\int\log(d\rho/d\mu)\,d\rho\), with value
\(+\infty\) when appropriate.
For finite positive measures \(\lambda_*,\lambda\), define
\[
 \mathcal H_{\rm fin}(\lambda_*\mid\lambda)
 =
 \lambda(\mathcal X)-\lambda_*(\mathcal X)
 +\int\log\frac{d\lambda_*}{d\lambda}\,d\lambda_*,
\]
with value \(+\infty\) when the integral is not well defined as a finite
relative entropy.  The weighted Volterra entropy is
\begin{equation}
 \mathcal V_\psi(u)
 =\mathcal H_{\rm fin}(\psi u_*\mid\psi u).
 \label{we:eq-entropy}
\end{equation}
It is nonnegative and vanishes exactly at \(u=u_*\).
If
\[
 u=z u_*+u^\perp,\qquad u^\perp\perp u_*,
\]
then
\begin{equation}
 \mathcal V_\psi(u)
 =\int\psi(z-1-\log z)\,du_*+\int\psi\,du^\perp.
 \label{we:eq-sing-entropy}
\end{equation}
The component singular with respect to \(u_*\) contributes its full
\(\psi\)-weighted mass. Thus the entropy does not require \(u\ll u_*\).

Define the symmetric kernel
\begin{align}
 S_N(x,y)
 ={}&
 \frac{\psi(x)C(x,y)+\psi(y)C(y,x)}2
 -\frac{\psi(x)-\psi(y)}{2N}\alpha(x,y)
 \nonumber\\
 &+\frac{\psi(x)(A\nu_*)(x)+\psi(y)(A\nu_*)(y)}{2N},
 \label{we:eq-kernel}
\end{align}
and its quadratic form
\[
 \mathcal S_N(v)=\iint S_N(x,y)\,v(dx)v(dy).
\]
The last term of \eqref{we:eq-kernel} accounts for the change of total
mass in the denominator of the transfer term. Antisymmetry alone does not cancel the weighted transfer terms or their
normalization correction.

\begin{proposition}[Balanced flux and weighted entropy]
\label{we:prop-identity}
Assume \eqref{we:eq-frozen} and \eqref{we:eq-adjoint}.  The measure
\begin{equation}
 J(dx,dy)=p\psi(x)b(y)m(y,dx)u_*(dy)
 \label{we:eq-flux}
\end{equation}
has equal first and second marginals, both equal to
\(-\psi h_*u_*\).
Let \(u_t=z_tu_*+u_t^\perp\) be a solution on a time interval on which
\(z_t\) is bounded below by a positive constant, uniformly on compact
time subintervals.  Then, almost everywhere in time,
\begin{equation}
 \frac{d}{dt}\mathcal V_\psi(u_t)
 =-\mathcal D_J(z_t)-\mathcal D_\perp(u_t)
  -\mathcal S_{N_t}(u_t-u_*),
 \label{we:eq-identity}
\end{equation}
where
\begin{align}
 \mathcal D_J(z)
 &=
 \iint
 \left[
 \frac{z(y)}{z(x)}-1-\log\frac{z(y)}{z(x)}
 \right]J(dx,dy),                                      \label{we:eq-dj}\\
 \mathcal D_\perp(u)
 &=
 p\int\frac{\psi(x)}{z(x)}\,d(Bu^\perp)_{\rm ac}(x).
 \label{we:eq-dsing}
\end{align}
Here the absolutely continuous part in \eqref{we:eq-dsing} is taken
relative to \(u_*\).  Both dissipations are nonnegative.
\end{proposition}

\begin{proof}
The first marginal in \eqref{we:eq-flux} is \(p\psi Bu_*=-\psi h_*u_*\).
The second marginal has density
\(pb(y)\int\psi(x)m(y,dx)=-\psi(y)h_*(y)\) relative to \(u_*\).
This proves the balance assertion without a detailed-balance
assumption.

The stationarity equation shows that \(pB\) maps measures absolutely
continuous with respect to \(u_*\) to measures with the same property.
For the frozen equation, the linear part of the entropy derivative
vanishes by \(\mathcal L_*^*\psi=0\).  The remaining part is
\[
 -\int\frac{\psi}{z}\,d(\mathcal L_*u)_{\rm ac}
 =
 -\int\psi h_*\,du_*
 -\iint\frac{z(y)}{z(x)}J(dx,dy)
 -\mathcal D_\perp(u).
 \]
The equal marginals give
\[
 \iint[\log z(y)-\log z(x)]\,J(dx,dy)=0,
 \]
and hence the frozen contribution is
\(-\mathcal D_J(z)-\mathcal D_\perp(u)\).

Write \(v=u-u_*\) and \(s=N-N_*\).  Since
\[
 \nu-\nu_*=\frac{v}{N}-\frac{s}{N}\nu_*,
 \]
the nonlinear difference is the multiplication operator
\[
 h_u-h_*=-Cv+\frac1NAv-\frac{s}{N}A\nu_*.
 \]
Its contribution to the entropy derivative is
\[
 \int\psi(h_u-h_*)\,dv=-\mathcal S_N(v),
 \]
which proves \eqref{we:eq-identity}.

For completeness, Lebesgue projection relative to \(u_*\) is a bounded
linear projection in total variation.  The absolutely continuous
density of a \(C^1\) measure-valued solution is therefore an absolutely
continuous curve in \(L^1(u_*)\).  On intervals where \(z_t\) has a
positive lower bound, the logarithm is Lipschitz on its range and the
integrated chain rule applies.  No upper bound on \(z_t\), and no
absolute continuity of \(u_t\) with respect to \(u_*\), is required.
\end{proof}

\subsection{A continuum convergence theorem}

Let \(I=[\ell,U]\subset(0,\infty)\) be a positively invariant mass
interval which contains \(N_*\) and eventually contains the mass of
every nonzero solution.  The interval supplied by the logistic
comparison is one such choice.  Assume
\begin{equation}
 \mathcal S_N(v)\geq0
 \quad\text{for every finite signed measure \(v\) and every \(N\in I\)}.
 \label{we:eq-psd}
\end{equation}
Since \(S_N=S_0+N^{-1}S_1\), condition \eqref{we:eq-psd} is equivalent
to its two endpoint versions at \(N=\ell,U\).

\begin{proposition}[Gram-matrix and finite-feature tests]
\label{we:prop-gram}
Suppose \(S_N\) is continuous on \(\mathcal X^2\), as is the case
when \(\psi\) is continuous.  For fixed \(N\), its quadratic form is
nonnegative on all finite signed measures if and only if
\[
 [S_N(x_i,x_j)]_{i,j=1}^k\succeq0
 \]
for every \(k\geq1\) and every finite collection
\(x_1,\ldots,x_k\in\mathcal X\).
For the family \eqref{we:eq-kernel}, it suffices to make these tests
at \(N=\ell,U\).
\end{proposition}
\begin{proof}
Testing atomic measures proves necessity.  Conversely, approximate
the positive and negative parts of a finite signed measure weakly
by finite atomic measures, with uniformly bounded total variation.
Continuity of \(S_N\) on the compact product space passes the
quadratic forms to the limit.  The endpoint assertion follows
because \(S_N\) is an affine function of \(1/N\).
\end{proof}

A useful sufficient certificate is a finite-feature representation
\[
 S_N(x,y)=f(x)^\top H_N f(y),
 \qquad f:\mathcal X\longrightarrow\mathbb R^k,
 \]
with \(f\) continuous and \(H_N\) symmetric.  Positive semidefiniteness
of \(H_\ell,H_U\), when \(H_N\) is affine in \(1/N\), proves
\eqref{we:eq-psd}. More precisely, positive semidefiniteness on
\(\operatorname{span}f(\mathcal X)\) is needed, and it is also
necessary for this representation.

\begin{theorem}[Adjoint-weighted convergence on compact trait spaces]
\label{we:thm-continuum}
Assume \(p>0\), \eqref{we:eq-frozen}, \eqref{we:eq-adjoint},
\eqref{we:eq-psd}, and
\begin{equation}
 m(y,\cdot)\geq\eta\,\nu_*(\cdot)
 \quad(y\in\mathcal X)
 \label{we:eq-minorization}
\end{equation}
for some \(\eta>0\).  Then \(u_*\) is the unique nonzero stationary
measure.  Every nonzero solution converges to \(u_*\) exponentially in
total variation after a finite entrance time.  The exponential rate
can be chosen to depend only on the coefficients, \(u_*,\psi,\eta\)
and \(I\).  A Feller assumption on \(m\) is not needed.
\end{theorem}

\begin{proof}
The frozen Markov dynamics dissipates changes in weighted composition
while preserving weighted mass. We first obtain this composition estimate,
then use the weighted quadratic form to control the remaining mass deviation.
For a state \(u\) with mass in \(I\), put
\[
 \lambda=\psi u,\qquad \lambda_*=\psi u_*,
 \qquad M=\lambda(\mathcal X),\qquad
 q=\lambda/M,\qquad \zeta=M/Z.
 \]
Then
\begin{equation}
 \mathcal V_\psi(u)
 =Z\bigl[\zeta-1-\log\zeta+\mathcal H(\varphi\mid q)\bigr].
 \label{we:eq-radial-angular}
\end{equation}
Here \(M=\int\psi\,du\) is weighted mass, \(q=\psi u/M\) is weighted
composition, and \(\zeta\) is the ratio of weighted masses. Thus the two
terms in \eqref{we:eq-radial-angular} measure deviations in mass and
composition, respectively. Write \(H=\mathcal H(\varphi\mid q)\).
The rate kernel
\eqref{we:eq-rate} satisfies
\[
 k(y,\cdot)\geq\kappa_0\varphi(\cdot),\qquad
 \kappa_0=\frac{p\eta b_-Z}{N_*\psi_+}>0.
 \]
Consequently
\[
 G=\kappa_0(\varphi\langle1,\cdot\rangle-I)+R,
 \]
where \(R\) is another conservative Markov generator and
\(R\varphi=0\).  The data-processing inequality for \(e^{tR}\),
together with convexity in the second argument of relative entropy,
gives
\[
 \mathcal H(\varphi\mid e^{tG}q)
 \leq e^{-\kappa_0t}\mathcal H(\varphi\mid q).
 \]
The frozen entropy dissipation at \(u\) is therefore at least
\(\kappa_0 ZH\).  In the notation of
Proposition~\ref{we:prop-identity},
\begin{equation}
 \mathcal D_J(z)+\mathcal D_\perp(u)\geq\kappa_0 ZH.
 \label{we:eq-markov-coercivity}
\end{equation}

Set
\[
 c_0=\int\psi(x)(Cu_*)(x)\,u_*(dx)>0,\qquad
 P=\sup_{N\in I}\|S_N\|_\infty.
 \]
The two transfer terms in \eqref{we:eq-kernel} cancel on the ray
spanned by \(u_*\), giving the identity
\begin{equation}
 \mathcal S_N(u_*)=c_0
 \quad\text{for every }N>0.
 \label{we:eq-radial-positive}
\end{equation}
Let \(e=u-\zeta u_*\).  By \eqref{we:eq-psd}, the square root of
\(\mathcal S_N\) is a seminorm, so
\[
 c_0(\zeta-1)^2
 \leq2\mathcal S_N(u-u_*)+2\mathcal S_N(e).
 \]
Moreover,
\[
 e=M\psi^{-1}(q-\varphi),\qquad
 \|e\|_{\rm TV}\leq\frac{M}{\psi_-}\|q-\varphi\|_{\rm TV}.
 \]
Pinsker's inequality therefore gives
\begin{equation}
 c_0(\zeta-1)^2
 \leq2\mathcal S_N(u-u_*)
   +4P\left(\frac{M_+}{\psi_-}\right)^2 H,
 \qquad M_+=\psi_+U.
 \label{we:eq-radial-control}
\end{equation}

Put \(M_-=\psi_-\ell\) and
\[
 K_R=\frac{1}{2\min\{1,M_-/Z\}^2}.
 \]
On the allowed mass interval,
\(\zeta-1-\log\zeta\leq K_R(\zeta-1)^2\).
Combining \eqref{we:eq-radial-angular} and
\eqref{we:eq-radial-control}, we obtain
\[
 \mathcal V_\psi(u)
 \leq
 Z\left[1+\frac{4K_RP M_+^2}{c_0\psi_-^2}\right]H
 +\frac{2ZK_R}{c_0}\mathcal S_N(u-u_*).
 \]
Thus \eqref{we:eq-identity} and
\eqref{we:eq-markov-coercivity} imply
\begin{equation}
 \frac{d}{dt}\mathcal V_\psi(u_t)
 \leq-\kappa\mathcal V_\psi(u_t),
 \qquad
 \kappa=
 \min\left\{
 \frac{\kappa_0}{1+4K_RP M_+^2/(c_0\psi_-^2)},
 \frac{c_0}{2ZK_R}
 \right\}>0.
 \label{we:eq-rate-explicit}
\end{equation}

We justify the use of the entropy for arbitrary initial measures.
Once the mass lies in \(I\), \(h_{u_t}\geq-K\) for a constant \(K\)
depending only on the data and \(I\), and
\[
 pBu_t\geq p\eta b_-\ell\,\nu_*.
 \]
Variation of constants implies, for every fixed \(s>0\),
\[
 u_{t+s}\geq
 \frac{p\eta b_-\ell}{N_*}
 \frac{1-e^{-Ks}}{K}\,u_*,
 \]
with the usual interpretation when \(K=0\).
Thus the density relative to \(u_*\) has a positive lower bound at
positive elapsed times, although a singular component can remain.
Proposition~\ref{we:prop-identity} applies and
\(\mathcal V_\psi(u_{t+s})<\infty\).

Finally, the elementary finite-measure entropy inequality
\[
 \|\lambda-\lambda_*\|_{\rm TV}^2
 \leq2\bigl[\lambda(\mathcal X)+\lambda_*(\mathcal X)\bigr]
       \mathcal H_{\rm fin}(\lambda_*\mid\lambda)
 \]
follows from
\((\sqrt z-1)^2\leq z-1-\log z\) and Cauchy--Schwarz.
It gives
\begin{equation}
 \|u_t-u_*\|_{\rm TV}
 \leq\frac{\sqrt{2(M_++Z)}}{\psi_-}
       \sqrt{\mathcal V_\psi(u_t)}.
 \label{we:eq-tv}
\end{equation}
Equations \eqref{we:eq-rate-explicit} and \eqref{we:eq-tv} prove the
claimed exponential convergence.  Applying this conclusion to a
stationary solution proves uniqueness.
\end{proof}

\begin{remark}[Weak convergence under strict positivity of the weighted form]
\label{we:rem-weak}
There is also a useful version without
\eqref{we:eq-minorization}.  Assume additionally that \(\psi\) is
continuous, and suppose
\(\mathcal V_\psi(u_0)<\infty\), the initial mass lies in \(I\), and
\(\mathcal S_N(v)>0\) for every nonzero finite signed \(v\) and every
\(N\in I\). Then \(u_t\rightharpoonup u_*\).
The strict positivity here separates distinct measures; no uniform
coercive lower bound in the total variation norm is assumed.
Indeed, approximation of \(u_0\) by
\((1-\varepsilon)u_0+\varepsilon[N_0/N_*]u_*\), which preserves its
mass \(N_0=u_0(\mathcal X)\), yields
\[
 \mathcal V_\psi(u_t)+
 \int_0^t\mathcal S_{N_s}(u_s-u_*)\,ds
 \leq\mathcal V_\psi(u_0).
 \]
Convexity and lower semicontinuity give
\(\mathcal V_\psi(u_0^\varepsilon)\to\mathcal V_\psi(u_0)\).
The density in each approximating solution remains bounded below on
finite time intervals by the multiplicative part of the equation;
the entropy inequality then passes to the limit by lower
semicontinuity.  The integrand is uniformly continuous in time,
because the orbit is uniformly Lipschitz in total variation on the
mass slab and \(S_N\) is continuous and uniformly bounded there.
It tends to zero.  Weak compactness and continuity of
\((N,u)\mapsto\mathcal S_N(u-u_*)\) identify every weak cluster point
as \(u_*\).  This argument gives weak convergence and does not imply
total variation convergence.
\end{remark}

\subsection{Finite-dimensional tests}

On a finite trait space, write
\[
 B_{ij}=b_jm(j,\{i\}),\quad A^\top=-A,\quad
 \Psi=\operatorname{diag}(\psi_1,\ldots,\psi_n).
 \]
We write \(\operatorname{Sym}(M)=(M+M^\top)/2\).
For a positive equilibrium \(u_*\), let
\[
 L_*=\operatorname{diag}(r-Cu_*+A\nu_*)+pB.
 \]
If \(p>0\) and \(B\) is irreducible, the equation \(L_*u_*=0\)
implies that zero is the Perron eigenvalue of \(L_*\), and there is
a positive left eigenvector \(\psi\).  The kernel
\eqref{we:eq-kernel} becomes the symmetric matrix
\begin{equation}
 S_N=
 \operatorname{Sym}(\Psi C)
 -\frac1N\operatorname{Sym}(\Psi A)
 +\frac1{2N}\left[
 \mathbf1(\Psi A\nu_*)^\top+
 (\Psi A\nu_*)\mathbf1^\top
 \right].
 \label{we:eq-matrix}
\end{equation}

\begin{corollary}[Two semidefinite tests]
\label{we:cor-finite}
Assume \(p>0\), \(B\) is irreducible, and \(u_*>0\) is stationary.
If
\[
 S_\ell\succeq0,\qquad S_U\succeq0,
 \]
then \(u_*\) is the unique nonzero stationary state and every nonzero
trajectory converges to it.  The convergence is exponential after
an initial transient.  No one-step minorization is required.
\end{corollary}

\begin{proof}
The affine dependence on \(1/N\) gives \(S_N\succeq0\) for all
\(N\in I\).  Every nonzero trajectory enters the strictly positive
orthant at every positive time, by irreducibility and comparison with
a positive multiple of \(e^{tpB}u_0\).
For positive \(u\), let \(z_i=u_i/u_{*,i}\) and
\(F_{ij}=p\psi_iB_{ij}u_{*,j}\).
The entropy identity reads
\[
 \dot{\mathcal V}_\psi
 =
 -\sum_{i,j}F_{ij}
 \left[\frac{z_j}{z_i}-1-\log\frac{z_j}{z_i}\right]
 -(u-u_*)^\top S_N(u-u_*).
 \]
The first term vanishes only if \(z_i=z_j\) on every mutation edge.
Irreducibility therefore forces \(u=cu_*\).
On this ray the quadratic term is
\((c-1)^2c_0\), which vanishes only at \(c=1\).
Entropy sublevel sets inside the mass slab are compact subsets of
the positive orthant.  LaSalle's principle proves convergence.

For the rate, the quadratic part of mutation dissipation at \(u_*\)
is
\[
 \frac12\sum_{i,j}F_{ij}
 \left(\frac{v_j}{u_{*,j}}-\frac{v_i}{u_{*,i}}\right)^2.
 \]
Its kernel is the one-dimensional space \(\operatorname{span}\{u_*\}\).
Adding \(v^\top S_{N_*}v\) makes the quadratic form positive
definite, by \eqref{we:eq-radial-positive}.
The entropy itself has a positive definite Hessian at \(u_*\).
A local entropy--dissipation estimate gives exponential convergence
once the trajectory enters a sufficiently small neighborhood.
\end{proof}

Mutation can also compensate for negative directions of \(S_N\).
The following criterion quantifies this possibility.

\Needspace{16\baselineskip}
\begin{corollary}[Mutation-augmented matrix criterion]
\label{we:cor-augmented}
Assume a finite trait space, \(p>0\), a strictly positive stationary
state \(u_*\), and a strictly positive adjoint vector \(\psi\) satisfying
\eqref{we:eq-adjoint}. Let \(I=[\ell,U]\) be a positively invariant
absorbing mass interval containing \(N_*\). Assume
\eqref{we:eq-minorization}, and define
\[
 Z=\psi^\top u_*,\qquad
 \varphi=\frac{\Psi u_*}{Z},\qquad
 R=\Psi-\varphi\psi^\top,
\]
\[
 \kappa_0=\frac{p\eta b_-Z}{N_*\psi_+},\qquad
 \beta=\frac{\kappa_0 Z}{2(\psi_+U)^2}.
\]
No positive semidefiniteness assumption on the unaugmented matrices
\(S_N\) is imposed.
If both matrices
\begin{equation}
 S_\ell+\beta R^\top R,\qquad
 S_U+\beta R^\top R
 \label{we:eq-augmented-matrices}
\end{equation}
are positive definite, then \(u_*\) is the unique nonzero stationary
state and every nonzero trajectory converges to it exponentially
after an initial transient.
\end{corollary}

\begin{proof}
For \(v=u-u_*\), \(M=\psi^\top u\), and \(q=\Psi u/M\),
\[
 Rv=\Psi u-M\varphi=M(q-\varphi).
 \]
Since \(Ru_*=0\) and \(\ker R=\operatorname{span}\{u_*\}\), this
term measures departure from the equilibrium composition and vanishes
along the equilibrium ray.
Pinsker's inequality gives
\[
 \mathcal H(\varphi\mid q)
 \geq\frac{\|Rv\|_2^2}{2(\psi_+U)^2}.
 \]
The frozen entropy dissipation is at least
\(\kappa_0 Z\mathcal H(\varphi\mid q)\), hence
\[
 \dot{\mathcal V}_\psi
 \leq-v^\top[S_N+\beta R^\top R]v
 \leq-\lambda_0\|v\|_2^2
 \]
for a positive \(\lambda_0\), by the two endpoint assumptions.
Minorization and the mass lower bound place each trajectory in a
fixed compact subset of the positive orthant after one additional
unit of time in the mass slab.
On that compact set, Taylor's formula gives
\(\mathcal V_\psi(u)\leq K\|u-u_*\|_2^2\).
The resulting differential inequality proves exponential
convergence and uniqueness.
\end{proof}

\subsection{Examples and boundaries of the criteria}

\begin{example}[Nonconstant adjoint weight and nonzero transfer]
\label{we:ex-two}
Take two traits and
\[
 b=(1,1),\quad r=\left(\frac3{10},\frac7{20}\right),\quad
 p=\frac15,\quad m(j,\{i\})=\frac12,
 \]
\[
 C=
 \begin{pmatrix}
  \frac12&\frac1{10}\\[1mm]
  \frac1{20}&\frac15
 \end{pmatrix},
 \qquad
 A=
 \begin{pmatrix}
 0&\frac3{20}\\[1mm]-\frac3{20}&0
 \end{pmatrix}.
 \]
Set \(d=b-r\) and realize \(A\) by the nonnegative transfer rates
\(\tau_{ij}=\max\{A_{ij},0\}\).
Then
\[
 u_*=(1,2)^\top,\quad \psi=(1,2)^\top,\quad
 h_*=\left(-\frac3{10},-\frac3{20}\right)^\top
 \]
satisfy both stationary equations.
The logistic mass interval can be chosen as
\[
 [\ell,U]=\left[\frac12,22\right].
 \]
The weighted matrices are
\[
 S_N=
 \begin{pmatrix}
 \frac12+\frac1{10N}&\frac1{10}+\frac3{40N}\\[1mm]
 \frac1{10}+\frac3{40N}&\frac25-\frac1{10N}
 \end{pmatrix}.
 \]
At the lower endpoint,
\[
 S_{1/2}=
 \begin{pmatrix}
 \frac7{10}&\frac14\\[1mm]\frac14&\frac15
 \end{pmatrix},
 \qquad \det S_{1/2}=\frac{31}{400}>0.
 \]
At the upper endpoint,
\[
 S_{22}=
 \begin{pmatrix}
 \frac{111}{220}&\frac{91}{880}\\[1mm]
 \frac{91}{880}&\frac{87}{220}
 \end{pmatrix},
 \qquad \det S_{22}=\frac{146231}{774400}>0.
 \]
Corollary~\ref{we:cor-finite} proves global convergence.
The mutation generator has the unique invariant probability
\((1/2,1/2)\), for which \(C\pi=(3/10,1/8)\) is not constant.
Thus the common-reference balance hypotheses do not hold.
The coefficient contraction criterion also fails, even after
recipient-centering:
\[
 \delta_{\rm rec}
 =\frac12\max_j(\max_i C_{ij}-\min_i C_{ij})=\frac9{40}.
 \]
Any mass interval containing \(u_*\) has \(U\geq3\), so its
frequency Lipschitz bound contains
\(5U\delta_{\rm rec}\geq27/8\), whereas every common-reset rate
satisfies \(\theta=p\eta b_-\leq1/5\).
\end{example}

\begin{example}[Mutation controls a negative competition direction]
\label{we:ex-three}
Let \(n=3\), \(P=I-\mathbf1\mathbf1^\top/3\), and take
\[
 b_i=1,\quad r_i=\frac12,\quad p=1,\quad
 m(j,\{i\})=\frac13,\qquad
 C=\mathbf1\mathbf1^\top-\frac1{20}P.
 \]
Thus \(C_{ii}=29/30\) and \(C_{ij}=61/60\) for \(i\ne j\).
For an arbitrary \(L\geq0\), set
\[
 A=L
 \begin{pmatrix}
 0&-1&1\\
 1&0&-1\\
 -1&1&0
 \end{pmatrix}.
 \]
Then
\[
 u_*=\frac12\mathbf1,\quad
 \psi=\mathbf1,\quad Z=\frac32,\quad
 \varphi=\frac13\mathbf1,\quad R=P,\quad\kappa_0=1.
 \]
Since \(A\varphi=0\), the transfer terms in \(S_N\) vanish for
every \(N\), and \(S_N=C\).
This matrix has eigenvalue \(-1/20\) on the zero-sum subspace, so
both the semidefinite condition \eqref{we:eq-psd} and the competition
condition on zero-mass measures in \eqref{ce:conditions} fail.
On the other hand \(U=90/29\) and
\[
 \beta=\frac{841}{10800},\qquad
 C+\beta P
 =\mathbf1\mathbf1^\top+\frac{301}{10800}P
 \]
is positive definite.
Corollary~\ref{we:cor-augmented} proves global convergence for every
transfer amplitude \(L\).
For \(L\geq1/2\), the coefficient contraction condition fails for
every potential subtraction: the three-edge circulation has
magnitude \(3L\), so \(\|\beta_h\|_\infty\geq L\) for every \(h\),
whereas the common-reset rate is at most \(1\).
\end{example}

\begin{example}[A continuum family with nonconstant adjoint weight]
\label{we:ex-continuum}
Let \(\pi_0\) be any probability measure on a compact trait space,
let \(\phi\in C(\mathcal X)\) be strictly positive and nonconstant,
let \(0<p\leq1\), and put \(m(y,\cdot)=\pi_0\), \(b\equiv b_0>0\),
\(\alpha=0\), and
\[
 C(x,y)=\frac{c}{\phi(x)},\qquad
 r(x)=\frac{r_0}{\phi(x)},
 \]
where \(c,r_0>0\) and \(r_0\leq b_0\min\phi\), so \(d=b_0-r\geq0\).
Writing \(m_\phi=\int\phi\,d\pi_0\), define
\[
 N_*=\frac{r_0+pb_0m_\phi}{c},\qquad
 \nu_*=\frac{\phi}{m_\phi}\pi_0,\qquad u_*=N_*\nu_*.
 \]
The adjoint function \(\psi=\phi\) satisfies
\[
 h_*=-\frac{pb_0m_\phi}{\phi},
 \qquad \mathcal L_*^*\phi=0.
 \]
The weighted kernel is the constant kernel \(S_N(x,y)=c\),
whose quadratic form is \(c[v(\mathcal X)]^2\). It is nonnegative
and vanishes on every zero-mass perturbation.  Moreover
\[
 \pi_0\geq \frac{m_\phi}{\max\phi}\nu_*.
 \]
Theorem~\ref{we:thm-continuum} therefore gives global exponential
convergence in total variation for every nonzero initial measure.
The competition potential \(C\pi\) is nonconstant for every
probability \(\pi\), so the common-reference balance assumption
cannot apply when \(\phi\) is nonconstant.
\end{example}

\begin{remark}[The spectral and entropy criteria are complementary]
\label{we:rem-nonnecessary}
The positive-semigroup reduction for constant competition can imply
global convergence even when the weighted quadratic form is indefinite.
For example, take two traits, \(A=0\), \(C_{ij}=1\), equal positive
birth rates, uniform irreducible mutation, and unequal growth
rates.  The frozen adjoint vector \(\psi\) is nonconstant, whereas
\[
 S_N=
 \begin{pmatrix}
 \psi_1&(\psi_1+\psi_2)/2\\
 (\psi_1+\psi_2)/2&\psi_2
 \end{pmatrix},
 \qquad
 \det S_N=-\frac{(\psi_1-\psi_2)^2}{4}<0.
 \]
Nevertheless normalized Perron--Frobenius dynamics yields global
convergence.  Failure of one structural criterion therefore
identifies a limitation of that argument, rather than instability
of the equilibrium.
\end{remark}

\section{Quantitative contraction under mutation mixing}
\label{ct:section}

This criterion compares two evolving populations without specifying a
stationary state. Mutation mixing contracts the difference of their frequencies.
Selection and transfer can increase this difference, and competition couples
it to the difference of their total masses. Two differential inequalities
control these effects together. The resulting test uses only coefficient
bounds and a minorization of the mutation kernel.

Throughout this section, the total variation norm is the full norm
$\|\sigma\|_{\mathrm{TV}}=|\sigma|(\mathcal X)$.  Assume that $p>0$ and
\begin{equation}
 m(x,\cdot)\geq \eta\pi_0(\cdot)\quad(x\in\mathcal X),\qquad
 \theta=p\eta b_->0,                                      \label{ct:minor}
\end{equation}
where $\pi_0$ is a probability measure and $b_-=\min b$.
No invariance assumption is imposed on $\pi_0$.

\begin{lemma}[The common-reset estimate]\label{ct:reset}
For every signed measure $\sigma$ of mass zero,
\[
 \|e^{tpQ}\sigma\|_{\mathrm{TV}}\leq
 e^{-\theta t}\|\sigma\|_{\mathrm{TV}}.
\]
If $Q\pi_0=0$, then, for probability measures $\nu$,
\[
 {\mathcal H}(\pi_0\mid e^{tpQ}\nu)
 \leq e^{-\theta t}{\mathcal H}(\pi_0\mid\nu),
\]
with the usual extended-valued interpretation.
\end{lemma}
\begin{proof}
Write $\mathsf P_{\pi_0}\mu=\mu(\mathcal X)\pi_0$ and
\[
 R=pQ-\theta(\mathsf P_{\pi_0}-I).
\]
The jump measure of $R$ from a point $y$ is
$pb(y)m(y,dx)-\theta\pi_0(dx)$, which is nonnegative by
\eqref{ct:minor}; its mass is $pb(y)-\theta$.  Thus $R$ is a bounded
conservative Markov generator.  Its semigroup is a total variation contraction
and preserves the zero-mass subspace.  On that subspace $pQ=R-\theta I$,
which proves the first assertion.

If $Q\pi_0=0$, then $R\pi_0=0$ and
\[
 e^{tpQ}\nu=e^{-\theta t}e^{tR}\nu+
                  (1-e^{-\theta t})\pi_0.
\]
Convexity of relative entropy in its second argument, followed by the
data-processing inequality for $e^{tR}$, proves the second assertion.
The data-processing inequality follows directly from conditional Jensen's
inequality applied to a joint measure with transition kernel $e^{tR}$.
\end{proof}

\subsection{Removing composition-neutral terms}

Choose arbitrary continuous functions $h,c$ on $\mathcal X$ and set
\begin{equation}
 \beta_h(x,y)=\alpha(x,y)-h(x)+h(y),\qquad
 E_c(x,y)=C(x,y)-c(y),\qquad \delta=\|E_c\|_\infty.
 \label{ct:gauges}
\end{equation}
The frequency equation is unchanged if its selection and transfer terms are
written using $a+h$ and $\beta_h$.  Its competition term depends only on $E_c$,
because the contribution of $c(y)$ cancels upon normalization.

The subtraction changes only the representation of the frequency equation;
the mass equation retains the full competition kernel. The smallest possible
value of $\delta$ is explicit:
\begin{equation}
 \delta_{\rm rec}
 =\frac12\max_{y\in\mathcal X}
       \left(\max_x C(x,y)-\min_x C(x,y)\right).
 \label{ct:recipient}
\end{equation}
It is attained by the continuous function
\[
 c_{\rm mid}(y)=\frac12\left(\max_xC(x,y)+\min_xC(x,y)\right).
\]
Indeed, for each fixed $y$, the best uniform approximation to $C(\cdot,y)$
by a constant is its midrange.  Compactness and continuity imply continuity
of both extremal functions of $y$.  In particular,
$\delta_{\rm rec}=0$ exactly when $C(x,y)=c(y)$.

Fix the positively invariant absorbing mass interval
\begin{equation}
 \ell=\frac{a_-}{2C_+},\qquad U=\frac{2a_+}{C_-}.
 \label{ct:slab}
\end{equation}
More generally, the proof below applies to any positively invariant absorbing
interval $[\ell,U]\subset(0,\infty)$.  Define
\begin{align}
 L&=\frac32\operatorname{osc}(a+h)+2\|\beta_h\|_\infty+5U\delta,
       & J&=2U\delta, \nonumber\\
 K&=\frac12\operatorname{osc}(a)
            +U\left(\frac12\operatorname{osc}(c)+2\delta\right),
       & \gamma&=\ell C_- .
 \label{ct:constants}
\end{align}

The constants $J$ and $K$ bound the influence of a mass difference on
frequency and of a frequency difference on mass, respectively. The condition
below requires the net mutation contraction and the mass damping to dominate
this coupling.

\begin{theorem}[A coefficient-based global contraction criterion]
\label{ct:main}
Assume \eqref{ct:minor}.  If $h,c$ can be chosen so that
\begin{equation}
 \theta>L,\qquad (\theta-L)\gamma>JK,                 \label{ct:criterion}
\end{equation}
then the equation has exactly one nonzero stationary measure $u_*$.
Every nonzero initial measure converges to $u_*$ exponentially in total
variation after entering the mass interval \eqref{ct:slab}.

More precisely, choose $q>0$ with
\[
 q\gamma>J,\qquad qK<\theta-L,
\]
and put
\[
 \lambda=\min\{\theta-L-qK,\ \gamma-J/q\}>0.
\]
For two solutions whose masses lie in $[\ell,U]$,
\begin{equation}
 \|\nu_t-\widetilde\nu_t\|_{\mathrm{TV}}
       +q|\log N_t-\log\widetilde N_t|
 \leq e^{-\lambda t}
 \left(\|\nu_0-\widetilde\nu_0\|_{\mathrm{TV}}
       +q|\log N_0-\log\widetilde N_0|\right).
 \label{ct:metric}
\end{equation}
The conclusions hold for measurable mutation kernels; the Feller property
is not needed.
\end{theorem}

\begin{proof}
Set $D=\|\nu-\widetilde\nu\|_{\mathrm{TV}}$ and
$E=|\log N-\log\widetilde N|$.
For any bounded function $f$ and zero-mass signed measure $\sigma$,
\begin{equation}
 |\sigma(f)|\leq \frac12\operatorname{osc}(f)
                         \|\sigma\|_{\mathrm{TV}}.    \label{ct:osc}
\end{equation}
Consequently the selection map
$S_f(\nu)=(f-\nu(f))\nu$ satisfies
\[
 \|S_f(\nu)-S_f(\widetilde\nu)\|_{\mathrm{TV}}
 \leq\frac32\operatorname{osc}(f)D.
\]
For a bounded antisymmetric kernel $\beta$, the map
$T_\beta(\nu)=(\beta\nu)\nu$ satisfies
\[
 \|T_\beta(\nu)-T_\beta(\widetilde\nu)\|_{\mathrm{TV}}
 \leq 2\|\beta\|_\infty D.
\]

Write
\[
 H(\nu)=\bigl(E_c\nu-\nu(E_c\nu)\bigr)\nu.
\]
Since $\|E_c\|_\infty=\delta$,
\begin{equation}
 \|H(\nu)\|_{\mathrm{TV}}\leq2\delta,\qquad
 \|H(\nu)-H(\widetilde\nu)\|_{\mathrm{TV}}\leq5\delta D.
 \label{ct:H}
\end{equation}
For the second estimate, expand the difference as
\[
 (E_c\nu-\nu E_c\nu)(\nu-\widetilde\nu)
 +\bigl(E_c(\nu-\widetilde\nu)
       -[\nu E_c\nu-\widetilde\nu E_c\widetilde\nu]\bigr)
                         \widetilde\nu.
\]
The three resulting bounds are $2\delta D$, $\delta D$, and $2\delta D$.
Since $|N-\widetilde N|\leq UE$, the competition difference is bounded by
$5U\delta D+2U\delta E$.  Variation of constants and
Lemma~\ref{ct:reset} therefore give the upper Dini inequality
\begin{equation}
 D^+\leq-(\theta-L)D+JE.                              \label{ct:D}
\end{equation}

For the logarithmic mass,
\[
 (\log N)'=\nu(a)-N\bar C(\nu).
\]
The decomposition $C=c(y)+E_c$ gives
\[
 |\bar C(\nu)-\bar C(\widetilde\nu)|
 \leq\left(\frac12\operatorname{osc}(c)+2\delta\right)D.
\]
Furthermore
\[
 \operatorname{sgn}(\log N-\log\widetilde N)
       (N-\widetilde N)\bar C(\nu)
 \geq \ell C_-E.
\]
Hence
\begin{equation}
 E^+\leq-\gamma E+KD.                                \label{ct:E}
\end{equation}
Multiplying \eqref{ct:E} by $q$ and adding \eqref{ct:D}
proves \eqref{ct:metric}.

The space $[\ell,U]\times\mathcal P(\mathcal X)$ is complete for the
distance in \eqref{ct:metric}.  Every fixed positive-time map is a strict
contraction and has a unique fixed point.  Commutation with all other
time maps implies that this fixed point is stationary.  Every stationary
nonzero measure has mass in $[a_-/C_+,a_+/C_-]$, so there are no stationary
measures outside the absorbing interval.  Finally,
\[
 \|N\nu-\widetilde N\widetilde\nu\|_{\mathrm{TV}}
 \leq U(D+E)
\]
transfers the estimate to the original population measures.
\end{proof}

\begin{corollary}[Recipient-independent competition]\label{ct:neutral}
If $C(x,y)=c(y)$, it suffices that, for some continuous $h$,
\[
 p\eta b_->
   \frac32\operatorname{osc}(a+h)
      +2\|\alpha-h(x)+h(y)\|_\infty.
\]
In particular, neither the size nor the oscillation of $c(y)$ enters the
frequency contraction condition.
\end{corollary}
\begin{proof}
Here $\delta=J=0$.  The frequency estimate is autonomous, and $q$ in
Theorem~\ref{ct:main} can be chosen sufficiently small.
\end{proof}

The constants in Theorem~\ref{ct:main} are explicit sufficient bounds.
For finite trait sets, the search over $h$ and $c$ involves only finitely
many oscillation and maximum-norm constraints.  The midrange choice
\eqref{ct:recipient} minimizes the direct contribution of competition to
the frequency estimate. Competition independent of the recipient trait
still affects the mass equation, but contributes no such frequency term.

\subsection{Dependence of the equilibrium on the coefficients}

The contraction also supplies a quantitative perturbation statement.
Write $\mathcal G=pQ$, and use tildes for a second coefficient collection.

\begin{corollary}[A perturbation bound for equilibria]\label{ct:perturb}
Suppose that both systems have the common invariant absorbing interval
$[\ell,U]$, and that the first system satisfies \eqref{ct:metric} with
$q,\lambda>0$.  Suppose the second system has a stationary measure
$\widetilde u_*$ in this interval.  Set
\begin{align*}
 \varepsilon_\nu
 &=\|\mathcal G-\widetilde{\mathcal G}\|_{\mathcal M\to\mathcal M}
   +\operatorname{osc}(a-\widetilde a)
   +2U\|C-\widetilde C\|_\infty
   +\|\alpha-\widetilde\alpha\|_\infty,\\
 \varepsilon_N
 &=\|a-\widetilde a\|_\infty
      +U\|C-\widetilde C\|_\infty.
\end{align*}
Then
\[
 \|\nu_*-\widetilde\nu_*\|_{\mathrm{TV}}
  +q|\log N_*-\log\widetilde N_*|
 \leq\frac{\varepsilon_\nu+q\varepsilon_N}{\lambda}.
\]
In particular, two coefficient collections satisfying a common strict
contraction bound have quantitatively close equilibria.
\end{corollary}
\begin{proof}
At a fixed state $(N,\nu)$, the two frequency vector fields differ by at
most $\varepsilon_\nu$ and the two logarithmic mass vector fields by at
most $\varepsilon_N$.  Repeat \eqref{ct:D}--\eqref{ct:E} for one trajectory
from each system, adding these forcing bounds.  The weighted distance
$d$ satisfies $d^+\leq-\lambda d+\varepsilon_\nu+q\varepsilon_N$.
Apply this inequality to the two stationary trajectories.
\end{proof}

For example, the operator perturbation is bounded by
\[
 \|pQ-\widetilde p\,\widetilde Q\|
 \leq 2\|pb-\widetilde p\,\widetilde b\|_\infty
 +\|\widetilde p\,\widetilde b\|_\infty
        \sup_x\|m(x,\cdot)-\widetilde m(x,\cdot)\|_{\mathrm{TV}}.
\]
The one-step minorization itself need not persist under small kernel
perturbations. The semigroup contraction does persist: on zero-mass
measures, variation of constants gives
\[
 \|e^{t\widetilde{\mathcal G}}\sigma\|_{\mathrm{TV}}
 \leq e^{-(\theta-\|\widetilde{\mathcal G}-\mathcal G\|)t}
                       \|\sigma\|_{\mathrm{TV}}.
\]
Thus the contraction argument of Theorem~\ref{ct:main} remains valid for
sufficiently small coefficient perturbations, using the reduced mixing
rate and a common absorbing interval. The contraction regime is therefore
open in the displayed operator and uniform norms, even though the
original one-step minorization need not persist.

\section{Examples separating the structural conditions}
\label{ex:section}

The preceding theorems impose different conditions on the coefficients.
The examples in this section identify several failures of implications
between positivity, mixing, uniqueness, and convergence.

\subsection{Complete-reset mutation can coexist with bistability}

\begin{proposition}[Two stable equilibria under strictly positive mutation]
\label{ex:bistability}
Let $\mathcal X=\{1,2\}$, $b=r=1$, $d=0$, $\alpha=0$, and
\[
 m(i,\{j\})=\frac12,\qquad
 C=\begin{pmatrix}1&3\\3&1\end{pmatrix},\qquad 0<p<1.
\]
Then the population equation has three nonzero equilibria, all strictly
positive. Two are asymptotically stable and the third is a saddle.
\end{proposition}
\begin{proof}
Write $N=u_1+u_2$ and $q=u_1/N$. Direct calculation gives
\begin{align*}
 N'&=N\bigl[1+p-N(1+4q(1-q))\bigr],\\
 q'&=(q-\tfrac12)\bigl[4Nq(1-q)-p\bigr].
\end{align*}
A nonzero equilibrium cannot have $q=0$ or $q=1$, since mutation
points into the interval. The three possibilities are
\[
 (N,q)=\left(\frac{1+p}{2},\frac12\right),
 \qquad
 (N,q)=\left(1,\frac{1\pm\sqrt{1-p}}2\right).
\]
The Jacobian at the central point is diagonal with eigenvalues
$-(1+p)$ and $(1-p)/2$.
At either outer equilibrium put $x=2q-1$, so $x^2=1-p$. The Jacobian is
\[
 \begin{pmatrix}
 -(1+p)&4x\\ px/2&-2x^2
 \end{pmatrix}.
\]
Its characteristic polynomial is $(\lambda+2)(\lambda+1-p)$.
Thus the two outer equilibria are hyperbolic sinks and the central
point is a hyperbolic saddle.
\end{proof}

The mutation component alone relaxes to the uniform frequency at rate $p$,
since the kernel satisfies a common-reset condition with $\eta=1$.
In the full equation, competition between different traits is three times
self-competition, and two asymmetric attracting equilibria remain for
$0<p<1$. Thus irreducibility and strict positivity of mutation alone
do not imply uniqueness. The negative competition direction
$(1,-1)$ prevents the common-reference competition condition from
holding.

\subsection{Periodic residents with a nonstationary population average}

Let
\begin{equation}
 A=\begin{pmatrix}
 0&-1&1\\1&0&-1\\-1&1&0
 \end{pmatrix},\qquad
 \pi=\frac13(1,1,1)^{\mathsf T}.
 \label{ex:rps}
\end{equation}
The interior solutions of $\dot q_i=q_i(Aq)_i$ preserve
$q_1q_2q_3$. For each value in $(0,1/27)$, its level set in the open
simplex is a smooth closed curve and the vector field never vanishes
on that curve. Hence every such level set is a periodic orbit.
The only interior stationary frequency is $\pi$.

If $b=r=C=1$, $d=p=0$, and $N_0=1$, these frequency orbits give
periodic population solutions of the original model.
The transfer rate $\tau_{ij}=\max\{A_{ij},0\}$ realizes the required
nonnegative horizontal-transfer rates.

The next variant exhibits the correlation between total mass and
composition explicitly.

\begin{proposition}[The mean of a periodic population need not be stationary]
\label{ex:nonstationary-mean}
Let $\mathcal X=\{1,2,3\}$, $b=r=1$, $d=p=0$, let $\alpha=A$ be
\eqref{ex:rps}, and set
\[
 C_{ij}=c_j,\qquad c=(1,2,3)^{\mathsf T}.
\]
There is a positive periodic population solution $u_t=N_tq_t$ whose
time average $\bar u$ is not an equilibrium, although
\[
 r-C\bar u+A\bar q=0
\]
at every trait.
\end{proposition}
\begin{proof}
Choose a nonconstant interior periodic frequency orbit $q_t$, extended
periodically to all $t\in\mathbb R$, and define
\[
 I_t=\int_0^\infty e^{-s}\,c^{\mathsf T}q_{t-s}\,ds,\qquad N_t=I_t^{-1}.
\]
Then $I_t'=c^{\mathsf T}q_t-I_t$, so
\[
 N_t'=N_t[1-N_tc^{\mathsf T}q_t].
\]
Competition is independent of the recipient, and $r$ is constant.
Thus $q_t$ solves the frequency equation independently of $N_t$,
and $u_t=N_tq_t$ is a positive periodic population solution.

Integrating $(\log q_i)'=(Aq)_i$ over one period gives $A\bar q=0$,
hence $\bar q=\pi$. Averaging the equation for $I$ yields
$\bar I=c^{\mathsf T}\bar q=2$.
The function $c^{\mathsf T}q_t$ is nonconstant, since a nonconstant
closed frequency orbit cannot lie in the affine line
$c^{\mathsf T}q=\mathrm{constant}$ inside the two-dimensional simplex.
Consequently $I$ is nonconstant. Strict Jensen inequality gives
\[
 \bar N=\overline{I^{-1}}>\frac1{\bar I}=\frac12.
\]
On the other hand, averaging $(\log N)'=1-Nc^{\mathsf T}q$ gives
$c^{\mathsf T}\bar u=1$.
If the strictly positive vector $\bar u$ were stationary, its
per-capita growth equations would therefore imply
$A(\bar u/\bar N)=0$. It would follow that
$\bar u=\bar N\pi$, and then
$1=c^{\mathsf T}\bar u=2\bar N$, a contradiction.
Finally, $C\bar u=1$ and $A\bar q=0$, proving the last assertion.
\end{proof}

This example realizes the two distinct environmental averages
$\bar u=\overline{Nq}$ and $\bar q$ in the complementarity and invasion
formulas. Their distinction persists even for an exact periodic solution.

\subsection{A comparison of the convergence mechanisms}

The examples in Section~\ref{we:section} distinguish the convergence criteria.
A normalized positive semigroup can converge when the unaugmented weighted
kernel is indefinite. The mutation-augmented weighted criterion can also control
arbitrarily strong circulation beyond the coefficient contraction bound.
Proposition~\ref{ex:bistability} shows that a mutation lower bound by itself
does not select a unique equilibrium. The spectral-edge examples of
Section~\ref{sp:sec:rank-one-condensation} show that the obstruction can also
be infinite dimensional: complete reset mutation may admit a family of
stationary measures with nonzero singular components relative to its
reset law.

\section{Discussion}
\label{disc:section}

\subsection{How to use the criteria}

The mass equation supplies the first reduction in every case.
It places every trajectory in a fixed positive mass interval and
excludes total extinction under the assumption $r_->0$.
If $p=0$, the initial support remains dynamically relevant, and every
monomorphic population has its own stationary mass.
Global uniqueness over all nonzero initial measures is therefore
impossible unless the trait space consists of one point.
The averaged-environment and dominance results provide statements with
the appropriate support-dependent scope.

For $p>0$, the accessible mutation class should be identified first.
An invariant closed class can be treated as its own trait space.
When competition is independent of the recipient and transfer is a
potential difference, the frequency equation is exactly a normalized
positive semigroup. In finite dimensions irreducibility of the mutation matrix then suffices.
In the continuum, Theorem~\ref{sp:thm:doob-positive-eigenfunction} combines
a common reset with a positive adjoint eigenfunction bounded above and
away from zero. The oscillation criterion constructs that eigenfunction
under a stronger coefficient inequality. Complete reset with a full-support
law already mixes the conservative mutation process, yet the rank-one
examples reach a spectral edge after selection is included. Mixing of
mutation alone therefore does not guarantee that the normalized population
semigroup converges in total variation to a common stationary frequency.

For general competition and circulation, a common reference measure
gives a direct entropy test. If that balance fails, the weighted
criterion uses a stationary population and the left eigenfunction of
its frozen operator. The corrected quadratic kernel $S_N$ contains
both the weighted antisymmetric interaction and the change in the
normalization $N^{-1}$. Once the stationary state, adjoint weight, and required mutation condition
are available, the remaining positivity test reduces in finite dimensions
to two endpoint matrices. Mutation dissipation can be added before testing
positivity, as in Corollary~\ref{we:cor-augmented}.
Pointwise positivity of $C$ describes competitive mortality; nonnegativity
of its quadratic form controls signed perturbations and is a separate condition.

The contraction criterion uses a different set of data. It can be
checked through a mutation minorization, coefficient oscillations,
and uniform norms without finding a stationary measure.
Subtracting a potential from transfer and a recipient-independent
term from competition can substantially reduce these bounds.
Strict contraction also gives quantitative stability of the
equilibrium under coefficient perturbations.

\subsection{What changes at the boundaries of the hypotheses}

Several boundaries are identified by explicit formulas.
Without Feller continuity, weak limits need not be stationary.
In the mutation-free cyclic-transfer example with constant competition,
conservation of a frequency entropy sustains periodic trajectories.
At the critical rank-one threshold $\rho=1$, an initial frequency
$\delta_{x_*}$ at a maximizer retains mass at least $(1+Gt)^{-1}$ on the
maximizing set, with $G=\max g$. This lower bound excludes exponential
convergence to the stationary frequency, which gives that set zero mass.
In the condensed regime $\rho<1$, an initial population with $u_0(K)=0$
continues to give $K$ zero mass at every finite time, whereas each stationary
frequency gives it mass $1-\rho$. Total variation convergence is therefore
impossible for these initial data, even when $K$ is a singleton and the
stationary frequency is unique.

The distinction between endpoint and time-averaged states is equally
substantive. A periodic resident can have identically zero averaged
fitness while its mean population is not stationary
(Proposition~\ref{ex:nonstationary-mean}).
For invasion and persistence, the relevant environment is an
invariant probability law. Checking isolated resident equilibria
alone does not control all boundary invariant laws, as the cyclic
competition example demonstrates.

\subsection{Questions suggested by the theory}

The following extensions require additional analysis.
\begin{enumerate}
\item
For mutation kernels satisfying only a multistep or
state-dependent mixing condition, one may seek nonlinear analogues
of generalized Doeblin and Harris estimates. The obstacle is to
control the time-dependent selection weights while keeping a
uniform estimate for differences of normalized trajectories.

\item
The weighted identity reduces convergence to a nonlinear quadratic form,
which includes competition and transfer corrections, and a frozen Markov
dissipation. A useful next step is to replace
the uniform reset assumption by a quantitative functional
inequality for the transformed generator. Any such extension must
also control the weighted total mass, since dissipation of the normalized
weighted composition vanishes on the entire ray of positive multiples of
the stationary population.

\item
In the rank-one condensed regime, positive initial mass on the maximizing
set determines the relative condensate weights explicitly. When that mass is zero,
the shifted linear population tends to zero and normalization
becomes singular. Multiple maximizers then require estimates of
their relative near-maximal contributions. Weak convergence of the frequency trajectory without time averaging
cannot be inferred from the stationary classification or from convergence
of its Ces\`aro averages.

\item
For recurrent residents, scalar invasion indices are replaced by
positive-operator growth rates when mutation couples the rare
traits. In finite dimensions, irreducible positive cocycles give
a principal exponent. For continuous trait classes, identification
of a principal direction requires additional compactness or
positivity beyond Feller continuity.

\item
Uniform versions of the convergence criteria could justify
interchange of large-time and mutation-limit procedures.
The present constants may degenerate when a mixing rate or
spectral gap tends to zero. Consequently the fixed-kernel results
do not settle the monomorphic continuation and polymorphic
questions for the noncompact, small-diffusion model studied in
\citet{GarrizMirrahimi2026}. That model also has a confining growth
function that is negative for large traits, so the positive-growth
mass bounds used here are unavailable in that form.
\end{enumerate}

\begingroup
\small
\setlength{\bibsep}{4pt}
\interlinepenalty=10000

\endgroup
\end{document}